\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1in,vmargin=0.94in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\dist}{dist}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\hypersetup{
  pdftitle={Pointwise Mott order and the planar conductivity coefficient},
  pdfauthor={Sayed Barez},
  pdfsubject={Low-frequency conductivity in the Anderson model}
}
\title{Pointwise Mott order and\\ the planar conductivity coefficient}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For the nearest-neighbor Anderson model on \(\mathbb Z^d\), \(d\ge2\),
we obtain sharp pointwise low-frequency conductivity bounds at
sufficiently large disorder. For an everywhere locally positive
rapidly decaying site density, the zero-temperature conductivity is
of order \(h^2(\log(1/h))^{d+1}\). In dimension two, for Gaussian
disorder in this regime, its leading coefficient is
\(\pi n(F)^2\int_{\mu_F(x)\le1}x_1^2\,dx\), where \(n(F)\) is
the density of states and \(\mu_F\) is the fixed-energy
Green-function decay norm. The density estimates use a local
equation test and two- and three-site coarea. The coefficient
uses a translation estimate for fixed-width logarithmic shells.
We also give the periodic approximation that allows a full-spectrum
localization input in place of the strong-disorder condition.
\end{abstract}

\section{Statement of the results}\label{sec:intro}

Let \(H=A+V\) on \(\ell^2(\Z^d)\), \(d\ge2\), with nearest-neighbor
adjacency \(A\) and independent real potentials of common density
\(\rho\). Assume that
\begin{equation}\label{eq:rapid}
        \sup_{u\in\R}(1+\abs u)^N\rho(u)<\infty
                         \qquad (N=0,1,\ldots).
\end{equation}
A bounded Borel version of the density suffices. The large-disorder
hypothesis is that, for some \(0<s<1\),
\begin{equation}\label{eq:large}
        2d\sup_{a\in\R}\int_{\R}\abs{u-a}^{-s}\rho(u)\,du <1 .
\end{equation}
It holds after sufficiently large fixed scaling of any site law
with \eqref{eq:rapid}. An alternative input in Section~\ref{sec:periodic}
is the full-spectrum eigenfunction correlator bound
\begin{equation}\label{eq:loc}
 \E\sum_a\abs{\psi_a(x)\psi_a(y)}\le C e^{-c\abs{x-y}},
\end{equation}
with simple pure point spectrum and complete real eigenbasis \((\psi_a)\).
We use supremum distance on lattice sites.

Set \(X(x)=x_1\), \(v=i[H,X]\), \(P_I=\mathbf1_I(H)\) and
\begin{equation}\label{eq:cc}
 M(I\times J)=\E\ip{\delta_0}{P_I vP_J vP_I\delta_0}.
\end{equation}
Writing \(h=E_2-E_1>0\), the positive-frequency conductivity measure
at Fermi energy \(F\) is
\begin{equation}\label{eq:conductivity-p}
 \Sigma_F(B)
   =\pi\int \mathbf1_B(h)\mathbf1_{\{E_1\le F<E_2\}}\,
                                 h^{-1}\,dM(E_1,E_2).
\end{equation}
This is the velocity-correlation normalization of
\cite[Proposition 3.10]{klm}. Appendix~\ref{sec:prelim}
records its eigenbasis form and the spectral inputs. For comparison,
the average in \cite[Theorem 2.3]{klm} is bounded by a
constant times \(h^2(\log(1/h))^{d+2}\).
Bounds on squares meeting the diagonal in the correlation measure
are studied in \cite{cgh}. Here the upper and lower estimates
concern the density at positive gaps, including intervals of
arbitrarily small width about a fixed gap.

\begin{theorem}[Pointwise order]\label{thm:point}
Assume \eqref{eq:rapid} and \eqref{eq:large}. On compact energy
intervals and for sufficiently small positive \(h=E_2-E_1\),
the measure \(M\) has a continuous density \(m(E_1,E_2)\) with
\begin{equation}\label{eq:point-order}
             m(E_1,E_2)\le C h^2(\log(1/h))^{d+1}.
\end{equation}
If \(\operatorname*{ess\,inf}_{I}\rho>0\) for every compact
interval \(I\), then also
\[
             m(E_1,E_2)\ge c h^2(\log(1/h))^{d+1}.
\]
The same bounds hold for the continuous conductivity density
\(\sigma_F(h)\) at zero temperature, with \(F\) in a compact interval.
The upper bound in particular permits a bounded uniform box law
at sufficiently large disorder.
\end{theorem}

For fixed deterministic \(E\), put
\(D_y=-\log\abs{G_E(0,y)}\) for \(y\ne0\), where
\(G_E=(H-E)^{-1}\) is taken on its spectral domain and applied
to the coordinate vectors. Appendix~\ref{sec:shell}
constructs a deterministic norm \(\mu_E\) whose value at \(y\)
gives the leading large-distance order of \(\E D_y\).
Set
\[
                  A(E)=\int_{\{\mu_E(x)\le1\}}x_1^2\,dx .
\]
Let \(n(E)\) be the density of states per site, with the representative
constructed in Section~\ref{sec:planar}.

\begin{theorem}[Planar coefficient]\label{thm:planar}
Let \(d=2\), and suppose that the site law is Gaussian at a strength
for which \eqref{eq:large} holds. Uniformly on compact energy intervals,
\begin{equation}\label{eq:planar-coeff}
 m(E,E+h)=h^2(\log(1/h))^3\bigl[n(E)^2 A(E)+o(1)\bigr]
                      \qquad (h\downarrow0).
\end{equation}
In particular,
\[
 \lim_{h\downarrow0}\frac{\sigma_F(h)}{h^2(\log(1/h))^3}
                             =\pi n(F)^2 A(F).
\]
\end{theorem}

\begin{corollary}\label{cor:planar}
The periodic approximation in Section~\ref{sec:periodic} permits
the full-spectrum localization input \eqref{eq:loc} in place of
\eqref{eq:large}. In dimension two this gives the coefficient for
the law of \(Y+\sigma Z\) at any fixed \(\sigma>0\), where \(Y\) is
bounded and \(Z\) is an independent standard Gaussian, using
\cite[Theorem 1]{gauss}. The same section treats densities that are
positive and \(C^2\) on a finite union of open intervals of full
site probability, with \eqref{eq:rapid} and the localization estimates.
For these laws \eqref{eq:planar-coeff} is an additive asymptotic,
and the equivalent is positive at energies with \(n(E)>0\).
\end{corollary}

Section~\ref{sec:pointwise} estimates the finite-volume density
after eliminating two site variables. For exceptional data the
argument uses a third variable and a local test on near equality
of squared solution amplitudes. Section~\ref{sec:planar} derives
the coefficient by proving a limiting marked distribution of
fixed-width logarithmic shells. The background arguments for
localization, the shell upper bound, and the two-energy lower
bound are included in the appendices.

\section{Finite-volume coarea and the pointwise order}\label{sec:pointwise}

\subsection{Finite boxes and available estimates}\label{pt:finite}

We first assume the strong-disorder condition and use finite Dirichlet cubes \(\Lambda\), and occasionally deterministic subsets thereof. Distances are in the maximum norm. All constants
are uniform on a fixed compact energy interval, and \(h<1\).
By the scalar Schur formula and \eqref{eq:large}, on every such subset
\setcounter{equation}{2}
\begin{equation}\label{pt:eq3}
\mathbb E|G_a(x,y)|^s\le C e^{-c|x-y|},\qquad G_a=(H-a)^{-1}.
\end{equation}
Indeed the diagonal estimate follows by conditioning off \(x\), and in the
off-diagonal formula the diagonal multiplies a sum of neighboring entries
of the deletion inverse. Subadditivity gives a factor smaller than one
per step after summing neighbors. The recursion terminates or reaches
the target after at least the stated distance. For any fixed product
of at most three inverses at either energy the norm of its column from
\(x\), multiplied pointwise by \(e^{\eta|\cdot-x|}\), has polynomial tail
at a sufficiently small fixed \(\eta>0\). Expand products, apply Hölder
at exponent \(s/3\) and sum the exponential convolutions with a smaller
rate. The same holds for finitely many neighboring inputs.

The full lattice has the almost sure spectral columns and exponential localization recorded in the appendices. The contraction in the strong-disorder condition gives those estimates. One
may also obtain convergence of finite columns about a fixed site
directly by restricting the larger column equation to a cube of radius
\(n\). Its boundary error is exponentially small in \(n\) outside a set
of exponentially small probability by \eqref{pt:eq3}. In that cube the inverse
norm is at most \(e^{c'n}\) with exponentially high probability for any
fixed \(c'>0\) by scalar spectral averaging and a union bound. Iteration
gives the same approximation for the indicated products, in a smaller
exponential weight. This argument applies with arbitrary deterministic
deletions and by intersecting the approximating cube with the graph.
The limit column solves the full rows and is unique by absence of an
eigenvalue at deterministic energy, also by scalar averaging. In
particular a mark consisting of one of these weighted norms can be
approximated using \(O((1+n)^d)\) variables with error \(Ce^{-cn}\) outside
probability \(Ce^{-cn}\), uniformly in the outer finite box.

Scalar averaging means that the expected diagonal of a spectral projection
on an interval is at most \(\|\rho\|_\infty\) times the length. To see
this integrate the imaginary part of the diagonal resolvent
\((V_x-b)^{-1}\) at upper half-plane energy in \(V_x\), then pass to the
Poisson limit. We also use, on an \(N\)-site set, the bound
\setcounter{equation}{3}
\begin{equation}\label{pt:eq4}
\mathbb P(\#\{\text{eigenvalues in }I\}\ge2)\le C N^2 |I|^2.
\end{equation}
In the second factorial moment expand one trace into sites and bound
the other trace minus one by the trace on the deletion of that site,
by eigenvalue interlacing. Apply scalar averaging first at the site
and then on the deletion.

Finite-box eigenvalues are simple and their real normalized eigenvectors
have nonzero coordinates almost surely. Further, for any two distinct
eigenvectors \(\alpha,\beta\) and distinct \(i,j\),
\[
 J_{ij}=|\alpha_i^2\beta_j^2-\beta_i^2\alpha_j^2|
\]
is nonzero almost surely. Here are details to justify using regular
coordinates. The discriminant is a nonzero polynomial by widely
separating potentials. Products of squared coordinates over all eigenvalues,
and products of squared Jacobians over all pairs, are symmetric rational
functions of the simple eigenvalues with polynomial coefficients in
the potentials, by the spectral projector formula. They are rational
in the potentials by symmetric polynomials. To check nontriviality
for each factor at once, take distinct diagonal values \(t_x\) and
hopping \(\epsilon\) near zero (rescale the matrix back afterwards).
The eigenvector from site \(a\), normalized to one there, has at \(x\)
leading term \(\epsilon^{\operatorname{dist}(a,x)}P_{ax}\) with graph
distance and
\(P_{ax}=\sum_{\text{shortest paths}}\prod_{y\ne a\text{ on path}}(t_a-t_y)^{-1}\).
This follows recursively from the eigenvector equation, and the coefficient
is nonzero as a rational function by taking \(t_a\) largest.
For sites \(i,j\), the leading ratio \(P_{ai}/P_{aj}\) from any \(a\)
can be compared to the ratio from another site \(b\). The following argument
gives a precise separation.
If the leading powers of \(\epsilon\) in the two ratios differ, there
is nothing to check. Otherwise choose \(x\) the farther of \(i,j\) from
\(a\) (either in a tie) and \(y\) the other. Then \(x\ne a,b\) since the
power for the ratio from \(b=x\) would be negative. \(P_{ax}/P_{ay}\)
has a genuine pole at \(t_x=t_a\) since shortest paths to \(y\) avoid \(x\)
and the residue in the numerator is nonzero by taking \(t_a\) above the
remaining values. The ratio from \(b\) is regular and nonzero generically
there by taking \(t_b\) largest. Thus even the squared ratios differ as
rational functions. This proves nontriviality. Throughout the proof
polynomial exceptional sets can be ignored under the product law.

The two-energy density may be calculated by changing \(V_i,V_j\) to
the ordered energies of \(\alpha,\beta\). The Jacobian is \(J_{ij}\) by
differentiation. For fixed exterior and energies there are at most
two regular preimages by the two bilinear determinant equations in Section\textasciitilde{}\ref{pt:regular}.
These assertions are used almost everywhere in the two energies. One
can cover the simple regular locus by countably many invertible patches,
make them disjoint, then apply ordinary changes of variables. This
also permits a measurable partition by the selected sites or by
other tests. Exterior deterministic poles are null. The off-diagonals
of the two-site Schur matrices are nonzero almost surely by a shortest
path cofactor (isolate the path by taking the other potentials large).
The fixed energies can likewise be restricted to where these facts hold
under the changes of variables. Analogous statements for a change on
three sites are proved where used.

\subsection{A local equation test}\label{pt:local}

We need a small-probability estimate uniform in unspecified boundary
values and even in arbitrarily large solution amplitudes.

Fix a site \(x\) and allow two real solutions \(U,V\) of the lattice equations
at energies \(E,E'\) on a neighborhood of \(x\), with at most two specified
exceptional sites where neither equation is imposed. Require
\(\max(|U_x|,|V_x|)\ge1\). Use the test on bulk sites, and also on sites
up to a cube boundary when there are no exceptional equations (omit
outside neighbors). For every \(B\) there is a fixed radius \(m\) with the
following property for sufficiently large cubes. If
\setcounter{equation}{4}
\begin{equation}\label{pt:eq5}
|U_z^2-V_z^2|\le h t \quad
  (|z-x|\le m,\ z\text{ not exceptional}),\qquad 0<t<1,
\end{equation}
then the potentials in that neighborhood satisfy a test of probability
at most \(C_B t^B\). One can omit up to three specified potential variables
from this test and still have the implication if their absolute values
are at most \(t^{-\xi}\), for a fixed \(\xi>0\) depending on \(B\). The bound
also applies if only the nonexceptional sites other than the center
are tested. In coarea applications with omitted values exceeding
\(t^{-\xi}\), one of their density factors is at most \(C_B t^B\), by the
hypothesis on \(\rho\). If the omitted site is not in the neighborhood
its value does not matter. These tests involve only the local variables
and the two fixed energies.

We give a proof. We first recall the elementary polynomial estimate used
below. A real polynomial of bounded degree in a bounded number of variables
with largest coefficient of modulus one is of absolute value at most
\(u\) on a set of Lebesgue measure at most \(C(1+T)^C u^c\) in \([-T,T]^n\),
for \(T\ge1\), \(0<u<1\). In one variable, interpolate at \(D+1\) points
separated by a constant times the set length, where \(D\) bounds the
degree. The coefficients are at most \(C_D u(1+T)^D\) divided by that
length to power \(D\). In more variables take a coefficient polynomial
in the remaining variables still having a unit coefficient, split at
its modulus \(\sqrt u\), and apply induction and the one-variable estimate.
This also bounds probabilities for independent variables of bounded density.

Here is the test in a single fixed patch. Choose a large fixed radius
\(r_0\) depending only on \(d\), and suppose there are no exceptional sites
in the patch of radius \(r_0\) about a center \(w\), intersected with the
graph. Require \eqref{pt:eq5} there. Suppose \(|U_w|\ge t^{a_0}\) for a small constant
\(a_0>0\) specified next. Restrict potentials for this argument to
\(|V_{\rm site}|\le t^{-\xi}\), where \(V_{\rm site}\) denotes the random
potential, as distinct from the second solution. Put \(n_0=(2r_0+1)^d\),
and choose \(a_0\) so small that \(8^{n_0+2}a_0<1/10\).
For some \(a\in\{a_0,8a_0,\ldots,8^{n_0}a_0\}\) every coordinate in
the patch has either \(|U_z|\ge t^a\) or \(|U_z|< t^{8a}\). This follows
from the disjoint half-open gaps. Call the first coordinates large.

Write \(S_r\) for the large sites within radius \(r\) of \(w\). For some
\(2\le r\le r_0\), \(|S_r|-|S_{r-2}|<|S_{r-2}|/(2D_d)\) with
\(D_d=9^d\). Otherwise the cardinality starting at one would grow at a
fixed geometric rate in the even radii, contradicting polynomial volume
for \(r_0\) large. Put \(S=S_r\). For each \(z\in S_{r-2}\) we obtain a
linear constraint on \(U|_S\) with residual at most \(C t^{7a}\), coefficients
bounded by two, at least one of absolute value one, and support within
two steps of \(z\). If a neighbor \(p\) is small, its first equation says
the sum of large neighbors of \(p\), including \(z\), has this bound, for
\(\xi<a_0\). Otherwise on \(z\) and its neighbors we have
\(V_y=\sigma_y U_y+O(h t^{1-a})\) for signs \(\sigma_y=\pm1\).
Subtracting the equations after sign correction gives
\[
 \sum_{y\sim z:\ \sigma_y\ne\sigma_z} U_y + (h/2) U_z
      =O(h t^{1-a-\xi}).
\]
If the energy labels are interchanged replace \(h\) here by \(-h\).
An empty sum is impossible for small \(t\). This proves the constraints.

Greedy selection at mutual distances greater than four gives at least
\(|S_{r-2}|/D_d\) constraints with disjoint supports. Correct one unit
coefficient in each row by changing its coordinate by \(O(t^{7a})\)
to meet all selected homogeneous equations exactly. The corrected vector
lies in a linear space of dimension strictly smaller than
\(|S_{r-1}|\). For every \(z\in S_{r-1}\) the potential is then within
\(C t^{4a}\) of
\[
 E_U-\frac{\sum_{y\in S:\ y\sim z} U_y^{\rm corr}}{U_z^{\rm corr}}.
\]
Here \(E_U\) is the energy of \(U\). Indeed the denominator is at least \(t^a/2\) and the original equation
bounds the effect of denominator changes by the same small error times
\(C(1+t^{-\xi})/t^a\). No upper bound on the coordinates was used.

The image in these \(|S_{r-1}|\) coordinates lies in the zero set of
a nonzero polynomial of bounded degree, uniformly in the linear space.
To see this, parametrize the space linearly. For all monomials in the
output of total degree at most \(D\) clear their denominators by a common
product of powers of the linear denominators. The resulting polynomials
in the input have degree \(O_{n_0}(D)\) and span a space of dimension
\(O_{n_0}(D^{\dim})\), smaller than the monomial count for a fixed
sufficiently large \(D\). Ignore parameterizations with a zero denominator
identically, which cannot arise here. Normalize the polynomial relation
by its largest coefficient. The actual potentials therefore satisfy
a polynomial test at level \(C(1+t^{-\xi})^C t^{4a}\). By the polynomial
estimate, choosing \(\xi\) sufficiently small, this has probability
\(C t^{c_0}\) with \(c_0>0\) uniform as \(\xi\) decreases further. Only finitely
many choices of patches relative to their center, support sets, signs,
rows and exponents occur. This proves the single-patch assertion.

For amplification interchange the solutions if necessary so that
\(|U_x|\ge1\). Choose a signed coordinate direction with the following
property. No exceptional site is in the open forward cone in which the
displacement in this direction exceeds the sum of the absolute transverse
displacements. Each exception forbids at most one direction and \(d\ge2\).
For the boundary version without exceptions choose a direction with
room in the cube. Starting from \(x\), use the equation one step forward
of the current site. At least one of its other neighbors has modulus
at least the current modulus divided by \(C t^{-\xi}\), or the site of the
equation itself does. Move to that site. Each move increases the forward
coordinate by one or two and stays in the closed cone, so every equation
used is in the open cone. Intersecting with a Dirichlet cube does not
alter the argument. Thus for a fixed sufficiently long sequence one
can select as many disjoint patches as desired about sites so obtained,
discarding those meeting exceptional sites, the original center or any
omitted variable. Choose the length to leave more than \(B/c_0\) patches,
then \(m\) large enough to contain them and \(\xi\) sufficiently small that
all their centers have modulus at least \(t^{a_0}\) for small \(t\). The
event of any unomitted potential in this fixed neighborhood exceeding
\(t^{-\xi}\) has probability \(O_B(t^B)\). Otherwise the independent patch
tests apply. Take the finite union over choices of the patches. This
proves \eqref{pt:eq5} with all the stated uniformity.

\subsection{Opposite pairs and the regular samples}\label{pt:regular}

Set \(E_1=E,E_2=E+h\), \(p_x=|\alpha_x\beta_x|\) and call \(i,j\) opposite if
\(\alpha_i\beta_i\) and \(\alpha_j\beta_j\) have opposite signs. Unless
otherwise specified a pair cost means its two-energy density with weight
\(p_i p_j\), summed over transitions having the stated restrictions,
without a volume factor. We use bulk sites for the remainder of this
section and Sections\textasciitilde{}\ref{pt:visible}--\ref{pt:third}.

Delete \(i,j\) and denote the exterior inverses by \(R_1,R_2\), the hopping
columns from these sites by \(\Gamma\). The two Schur matrices are
\[
 S_1=\begin{pmatrix}u&k\\k&v_0\end{pmatrix},\qquad
 S_2=\begin{pmatrix}u-ha&l\\l&v_0-hb\end{pmatrix}.
\]
Here \(u,v_0\) are translates of the two potentials and
\(C_0=(S_1-S_2)/h=I+\Gamma^* R_1 R_2\Gamma\).
Write \(s=\alpha_j/\alpha_i\), \(-t=\beta_j/\beta_i\), so \(st>0\).
At a root \(u=-ks\), \(v_0=-k/s\), \(u-ha=lt\), \(v_0-hb=l/t\).
The coarea factor from two-site elimination, without bounded densities,
is
\setcounter{equation}{5}
\begin{equation}\label{pt:eq6}
\mathcal R=\frac{p_i p_j}{J_{ij}}
 =\frac{1}{|s/t-t/s|}
 =\frac{|kl|/h^2}{\sqrt{|(ab-(k+l)^2/h^2)(ab-(k-l)^2/h^2)|}}.
\end{equation}
These identities follow by multiplying the two diagonal equations. In
particular \(ab-(k+l)^2/h^2=(kl/h^2)(s/t+t/s-2)\).
Put \(D=\operatorname{diag}(1,-1)\) and
\[
 A=(S_1-D S_2 D)/h=\begin{pmatrix}a&(k+l)/h\\(k+l)/h&b\end{pmatrix}.
\]
At a simple eigenvalue \(\mu\) of \(A\) with unit real eigenvector \(c\),
extend \(c\) and \(Dc\) by \(-R_1\Gamma c,-R_2\Gamma Dc\) respectively to
solutions \(U,V\) off \(i,j\). For each exterior site \(z\) differentiation
gives
\setcounter{equation}{6}
\begin{equation}\label{pt:eq7}
\partial_z\mu=(U_z^2-V_z^2)/h.
\end{equation}
Indeed a Schur complement derivative in a diagonal exterior variable
is the outer product of its two extension coefficients there. The
eigenvalues are simple almost surely, since \(k+l\) is a nonzero rational
function (isolate one shortest path with large potentials of one sign
to check this). For each variable separately, a prescribed value of
\(\mu\) has boundedly many regular preimages, uniformly in box size.
Each entry of \(A\) is a sum of two fractional linear functions by
rank-one elimination. The cleared characteristic equation therefore
has bounded degree in that variable. Identically vanishing equations
give no regular preimages for the constant simple branch.

Let \(M_o\) be two plus the sum of the exponentially weighted column
norms of \(R_k^q\Gamma_x\), \(k,q\in\{1,2\}\), \(x=i,j\), centered at
\(x\) at a small fixed rate as in Section\textasciitilde{}\ref{pt:finite}. Call data regular here if
\(M_o\le h^{-\lambda}\) with fixed \(\lambda=1/20\). Then
\(\|(R_1-R_2)\Gamma\|\le h M_o\) by scalar spectral calculus, and
\(C_0\) differs from both \(I+\Gamma^* R_k^2\Gamma\) by \(O(hM_o^2)\).
Thus \(C_0\ge I/2\). For opposite solutions we necessarily have \(kl>0\).
Otherwise \(|k+l|/h\ge\sqrt{ab}\) by \eqref{pt:eq6}, contradicting
\(|k-l|/h<\sqrt{ab}\). It follows that \(|k|+|l|\le h\sqrt{ab}\) and
\(A\) is positive definite at regular roots. Put \(m_0=\min(a,b)\)
and let \(\mu\) be its smaller eigenvalue. Since the other eigenvalue
is at least \(\max(a,b)\), \eqref{pt:eq6} gives
\setcounter{equation}{7}
\begin{equation}\label{pt:eq8}
\mathcal R^2\le\frac{|kl|}{4h^2\det A}
 \le C\min(1,|k|/h)\frac{m_0}{\mu}.
\end{equation}
The first inequality uses \(ab-(k-l)^2/h^2\ge4kl/h^2\).

We will show that the regular pair cost is at most
\setcounter{equation}{8}
\begin{equation}\label{pt:eq9}
C\mathbb E Y,\quad
 Y=(1+|D_{ij}-L|)^{-P},\quad
 D_{ij}=-\log |G_E(i,j)|,\qquad P=2d+4,
\end{equation}
using the full finite inverse, including the two independent dummy site
potentials. This last convention does not condition the eliminated
potentials at a root.

For clarity here are the weighted probability estimates. For any
event \(B\) whose conditional probability given all but \(n\) specified
variables is at most \(q\), one has for any \(0<\theta<1\)
\setcounter{equation}{9}
\begin{equation}\label{pt:eq10}
\mathbb E[Y1_B]\le C_\theta(1+n)^C q^\theta\mathbb E Y.
\end{equation}
Redrawing one variable changes \(D_{ij}\) by a quantity of uniformly
bounded moments of every fixed order, conditionally off that variable.
The Green entry is a ratio of affine functions, and the log of
\(|V-b|/(1+|b|)\) has uniformly bounded absolute moments by bounded
density and rapid decay. Nonzero entries hold almost surely. Redraw
\(n\) variables successively, conditionally off their set. The total
change has \(L^p\) norm \(O_p(n)\) by the triangle inequality. The ratio
of the two \(Y\) values is bounded by \((1+|\text{change}|)^P\). Apply
Hölder, or compare both copies to the value of \(Y\) at a conditional
median of \(D_{ij}\). In detail the conditional \(L^p\) norm of the
deviation from a median is also \(O_p(n)\) by comparison to an independent
copy on the other side of the median. The median value of \(Y\) is at
most \(C(1+n)^P\) times its conditional mean by Markov and the ratio
bound. This proves \eqref{pt:eq10}.

Put \(M= M_o+|V_i|+|V_j|+\|G_E\delta_i\|+\|G_E\delta_j\|\).
Under the probability weighted by \(Y/\mathbb E Y\),
\setcounter{equation}{10}
\begin{equation}\label{pt:eq11}
\mathbb P_Y(M>e^n)\le C e^{-cn},\qquad n\ge0.
\end{equation}
Indeed start each local approximation of Section\textasciitilde{}\ref{pt:finite} at radius \(r=\lceil n\rceil+C\).
Mark an initial estimate above a fixed fraction of the threshold or
any change larger than \(2^{-j}\) on doubling from \(2^{j-1}r\) to \(2^j r\).
The probabilities are \(C e^{-c 2^j r}\) including \(j=0\) by Section\textasciitilde{}\ref{pt:finite}, with
a possible change of constants for bounded \(n\). Use \eqref{pt:eq10} and sum.
The site potentials themselves obey the required weighted tail estimate directly by \eqref{pt:eq10}.
The Schur compression identity
\(k=-G_E(i,j)/\det(G_E|_{\{i,j\}})\) implies
\setcounter{equation}{11}
\begin{equation}\label{pt:eq12}
|\log(|k|/h)-(L-D_{ij})|\le C\log M,
\end{equation}
since the compression and its inverse \(S_1\) each have norm \(O(M)\).
On regular opposite data \(|k|/h\le C M^2\), hence
\(\min(1,|k|/h)^{1/2}\le C(1+\log M)^P Y\). This follows by \eqref{pt:eq12} and
the exponential decay when the log ratio is negative.

It remains to integrate the square-root factor in \eqref{pt:eq8} on the same
weighted law. On \(e^n\le M<e^{n+1}\), for the extensions in \eqref{pt:eq7},
\[
 \|U\|^2+\|V\|^2\ge 2(a c_1^2+b c_2^2)-O(h M_o^2)\ge c' m_0.
\]
The opposite signs on the second input cancel the cross term of \(C_0\).
Thus some coordinate of either solution within \(C(n+1)\) of one of the
two sites has modulus at least \(c\sqrt{m_0}(1+n)^{-d/2}\) by the
weighted norms. Apply Section\textasciitilde{}\ref{pt:local} to the two solutions divided by this lower
threshold. The exceptional equations are \(i,j\). For \(0<u<1\), the
event \(0<\mu\le u m_0\) on this range of \(M\) has weighted probability
at most
\setcounter{equation}{12}
\begin{equation}\label{pt:eq13}
C(1+n)^C u^{3/4}.
\end{equation}
Indeed except for tests of unweighted probability \(C t^{B}\) in a
fixed neighborhood of one of \(O((1+n)^d)\) possible centers we have
\(|\partial_z\mu|\ge c m_0(1+n)^{-d}t\) for some such local exterior
variable. Put \(t=u^{1/10}\) and \(B=20\). Partition \(m_0\) into \(O(n+1)\)
dyadic ranges from \(1/2\) to \(C e^{2n}\). On a range \(m_0\in[b_0,2b_0]\),
for fixed \(z\) the conditional probability in this variable is at most
\(C(1+n)^d u/t\), by \eqref{pt:eq7}, bounded multiplicity and a one-variable change
of variables on \(0<\mu\le 2u b_0\). Apply \eqref{pt:eq10} with \(\theta=9/10\)
to this and the local tests, and sum the choices, proving \eqref{pt:eq13}.
The neighborhoods used here are bulk if the sites have distance
\(C_1L\) from the boundary with sufficiently large \(C_1\), using
\(M_o\le h^{-\lambda}\) to cap the radius needed to find a large
coordinate even when the dummy marks in \(M\) are larger.

Interpolating \eqref{pt:eq13} with \eqref{pt:eq11}, for instance keeping power \(4/5\) of
\eqref{pt:eq13}, gives a bound \(C e^{-cn}u^{3/5}\). Dyadic integration controls
\((m_0/\mu)^{1/2}\) with any fixed polynomial weight in \(1+n\). Using
\eqref{pt:eq8},\eqref{pt:eq12} proves \eqref{pt:eq9}, with the bounded densities and at most two
regular roots included.

\subsection{Rare samples with a visible opposite pair}\label{pt:visible}

Call the pair visible if \(p_i,p_j\ge\delta\), \(0<\delta\le1\). For
\(|i-j|\le C_2 L\), we prove that its cost on \(M_o>h^{-\lambda}\) is at most
\setcounter{equation}{13}
\begin{equation}\label{pt:eq14}
C\delta^{-C} h^{c}.
\end{equation}
Constants may depend on \(C_2\). The exponents are independent of
\(\delta,h\). We will use this assertion only at polynomial visibility
in \(L\) and at \(\delta=h^\kappa\) with sufficiently small fixed \(\kappa\).

First record a crude bound using elimination of \(i,z\) where \(z\) is
chosen within a fixed distance of \(i\). Put
\[
 T_i=\max_{0<|z-i|\le m}\frac{J_{iz}}{p_i^2}
     =\max_z |(\alpha_z/\alpha_i)^2-(\beta_z/\beta_i)^2|.
\]
For \(T_i\le h t\), Section\textasciitilde{}\ref{pt:local} applies to the actual eigenvectors divided by
their coordinates at \(i\), with no exceptional equations, and with
\(i,z\) omitted. Choose the maximizing \(z\). On \(T_i\ge h\) the coarea
cost for weight \(p_i^2\) is at most \(1/h\) times the bounded density
factors. On \(ht/2\le T_i<ht\) the bound is \(2/(ht)\) and we gain
\(O_B(t^B)\) in the integral by \eqref{pt:eq5} or an omitted density factor.
Consequently if a further restriction implies for each selected \(z\)
an event of probability \(q\) on the variables off \(i,z\), the cost
for \(p_i^2\) is at most
\setcounter{equation}{14}
\begin{equation}\label{pt:eq15}
C h^{-1} q^{3/4}.
\end{equation}
Take the minimum of the two probability bounds, interpolate and sum
dyadically with \(B\ge 8\). The same holds if instead of an event the
product of the two bounded densities already supplies the factor \(q\),
or with both alternatives. For a visible pair the cost for \(p_i p_j\)
is at most \(\delta^{-1}\) times this. The neighborhood radius used
for \eqref{pt:eq15} can be fixed once with \(B=20\).

Let \(w_1,w_2\) be the exterior restrictions of the normalized
eigenvectors and \(c_1,c_2\) their pair coordinates. The matrix
\((c_1,c_2)\) has determinant of modulus at least \(2\sqrt{p_i p_j}\)
by opposite signs. Say orientation 1 is usable if
\(h\|R_1 w_2\|\le 100\), and similarly orientation 2 with indices
exchanged. For a usable orientation 1,
\setcounter{equation}{15}
\begin{equation}\label{pt:eq16}
\|R_1\Gamma\|\le C/\delta,\qquad |k|\le Ch/\delta^2.
\end{equation}
Indeed \(R_1\Gamma(c_1,c_2)=(-w_1,-w_2+h R_1 w_2)\).
Also \(S_1c_1=0\) and \(S_1c_2=h(c_2-\Gamma^* R_1 w_2)\), where the
second term inside parentheses is bounded by \(C/\delta\) by symmetry
and the first bound. This proves \eqref{pt:eq16}. We first dispose of failure
of both orientations.

In that case there are unit exterior vectors \(q_1,q_2\) proportional to
\(R_1 w_2,R_2 w_1\) with residuals at their respective energies of
norm at most \(h/100\) for the exterior operator. Their mutual inner
product has absolute value at most \(1/50\) by subtracting the two
equations. Extend them by zero on the pair. The pair rows then have
norm at most \(Ch/\delta\) since for \(a,b\in\{1,2\}\)
\[
 |\langle \Gamma c_a,q_b\rangle|
   =|\langle w_a,(H_{\rm ext}-E_a)q_b\rangle|\le 2h
\]
and \((c_1,c_2)\) is invertible with inverse norm \(C/\delta\).
Thus the two eigenvectors together with these two vectors span a
four-dimensional space with residual at \(E\) at most \(Ch/\delta^2\)
times the vector norm. Indeed the coefficients of the two eigenvectors
are bounded by \(C/\delta\) times the norm by restricting to the pair,
and the remaining coefficients satisfy the same bound by the Gram
matrix of \(q_1,q_2\).

To localize this assertion when using \eqref{pt:eq15}, for each crude pivot
\(z\) delete \(i,j,z\) (a repeated site only once). On this deletion
require all inverse products through length two at either energy from
neighbors of the deleted sites to have the weighted norms of Section\textasciitilde{}\ref{pt:finite}
at most \(h^{-D_0}\) with \(D_0\) large. This costs exceptional probability
\(O(h^{10})\) on the variables off \(i,z\). On the good event the two
eigenvectors and the \(q_b\) each have norm at most \(h^3\) outside a
cube of radius \(C_3 L\) about \(i\), with fixed \(C_3\) large. For the
eigenvectors solve on the deletion using the deleted-site coordinates,
of modulus at most one. For \(q_b\) the extra exterior input is a scalar
of modulus at most \(h/100\) times \(w_{3-b}\). Its restriction to the
deletion is the eigenvector formula just given. Thus only the indicated
products and bounded coefficients occur. The same bound applies
on the outermost two layers by increasing \(C_3\).

Intersect the four-dimensional space with the two conditions of
vanishing at \(i,z\). This leaves dimension at least two. Restrict
to the cube with \(i,z\) removed, obtaining two independent approximate
eigenvectors with a subspace residual bound \(Ch/\delta^2\). Indeed
the restriction loses at most \(C h^3/\delta\) in relative norm and
adds at most that much residual by the boundary hopping. Here and
below we may take \(\delta\ge h^{1/4}\), as sufficient for all uses of
\eqref{pt:eq14}. For smaller \(\delta\) the crude bound \eqref{pt:eq15} implies \eqref{pt:eq14} on
enlarging its power of \(\delta^{-1}\). By the spectral theorem the
deleted cube must have at least two eigenvalues in an interval of
radius \(Ch/\delta^2\) about \(E\) with a large enough constant. This
event off \(i,z\) has probability at most \(C(1+L)^{2d}h^2\delta^{-4}\)
by \eqref{pt:eq4}. Estimate \eqref{pt:eq15} gives the gain in \eqref{pt:eq14}. This step controls
very close poles at the two energies without taking a joint negative
moment of exterior inverse norms.

\subsection{Three variables for one usable orientation}\label{pt:third}

We treat orientation 1. For the other interchange energies and use
the signed difference in place of \(h\) in identities. All bounds use
its modulus. Put \(r_*=|s/t-t/s|\) in \eqref{pt:eq6}.
If \(r_*\ge h^{b_0}\) for a small fixed \(b_0>0\), the cost on
\(M_o>h^{-\lambda}\) is at most \(C h^{-b_0}\mathbb P(M_o>h^{-\lambda})\),
which is \(O(h^c)\) on choosing \(b_0\) small by Section\textasciitilde{}\ref{pt:finite}. For
\(h^{2/3}\le r_*< h^{b_0}\) use the following split.

If the larger absolute eigenvalue of \(A\) is at least \(1/4\), then
\setcounter{equation}{16}
\begin{equation}\label{pt:eq17}
\mathcal R^2\le C \delta^{-C}/\min_{\mu\in\operatorname{spec} A}|\mu|.
\end{equation}
Indeed use \eqref{pt:eq6} and \(|ab-(k-l)^2/h^2|\ge4|kl|/h^2\) on opposite
roots, an identity consequence of \(s/t+t/s\ge2\). For \(|l|\le2|k|\)
use \eqref{pt:eq16}, otherwise the larger absolute eigenvalue is at least
\(|k+l|/h\ge|l|/(2h)\). This proves \eqref{pt:eq17}. The probability that the
smaller absolute eigenvalue is below \(u<1\) is at most \(C u^{4/5}\).
Use \eqref{pt:eq7},\eqref{pt:eq5} with \(t=u^{1/10}\) and \(B=20\) at a pair site where the
unit input has modulus at least \(1/\sqrt2\), then integrate in a
variable with large derivative as in \eqref{pt:eq13}, now with no weight or
dyadic scales. Thus \eqref{pt:eq17} gives a \(6/5\) moment bound \(C\delta^{-C}\)
on this part, sufficient by Hölder and the tail of \(M_o\).
If instead \(\|A\|<1/4\), then \(a<1/4\) gives
\setcounter{equation}{17}
\begin{equation}\label{pt:eq18}
1+\langle R_1\Gamma_i,R_2\Gamma_i\rangle<1/4.
\end{equation}
We need probability better than \(h^{2/3}\) up to powers of visibility.
The following verification is useful even on very large outer boxes.

Let \(Q\) be the exterior cube of radius \(C_4 L\) about \(i\) with both
pair sites removed, using large fixed \(C_4\). Except with probability
\(O(h^{10})\) the two exterior columns from \(\Gamma_i\) differ from
those of \(Q\) in norm by at most \(h^3\) and the two full exterior
norms are at most \(h^{-D_1}\) for fixed large \(D_1\). We may take the
approximation error \(h^{D_1+4}\) by further enlarging \(C_4\) (see Section\textasciitilde{}\ref{pt:finite}).
Thus \eqref{pt:eq18} forces a negative inner product also in \(Q\). By expanding
in its eigenbasis this requires an eigenvalue strictly between
\(E_1,E_2\) in \(Q\). Scalar averaging costs \(C(1+L)^d h\) on the exterior.
Multiplying by \(h^{-2/3}\) as in \eqref{pt:eq6} suffices.

It remains to treat \(r_*<h^{2/3}\) on \(M_o>h^{-\lambda}\).
Use the coordinates \((E_1,s)\) on the pair and subsequently change
one more potential \(V_z\) to \(E_2\) while holding \(E_1,s\) fixed.
Write \(X_z,Y_z\) for the entries of \(-R_1\Gamma\) in row \(z\) and
\(B_z\) for the \(z\) entry of the second eigenvector divided by its
\(i\) coordinate. The absolute derivative of \(E_2\) in this change
is \(|F_z|\) divided by the squared norm of that second rescaled
eigenvector, where
\setcounter{equation}{18}
\begin{equation}\label{pt:eq19}
\begin{split}
 F_z&= B_z^2-X_z^2-t^2Y_z^2-(s+t^2/s)X_zY_z\\
    &= B_z^2-(X_z+q Y_z)^2+(q^2-t^2)Y_z^2,
       \qquad q=(s+t^2/s)/2.
 \end{split}
\end{equation}
Indeed the first pair potentials are determined by \(u=-ks\),
\(v_0=-k/s\). Differentiating gives \(-X_z^2-s X_z Y_z\) and
\(-Y_z^2-X_z Y_z/s\) for their derivatives, respectively, and
differentiation of \(E_2\) gives \eqref{pt:eq19}.
The absolute Jacobian of \((E_1,s)\mapsto(V_i,V_j)\) at fixed
exterior is \(|k|\|\alpha/\alpha_i\|^2/s^2\). To verify it,
the derivatives in \(s\) are \((-k,k/s^2)\) and
\(\partial_{E_1}V_i+s^2\partial_{E_1}V_j=\|\alpha/\alpha_i\|^2\)
by the eigenvalue derivative. Therefore the coarea factor for \(p_i p_j\)
per unit \(ds\) after eliminating \(V_i,V_j,V_z\) is
\setcounter{equation}{19}
\begin{equation}\label{pt:eq20}
\frac{|k t/s|}{|F_z|}.
\end{equation}
For fixed energies and \(s\) the number of regular inverse images is
bounded absolutely. Indeed both pair potentials are fractional linear
functions of \(V_z\) with the same pole by the first Schur formula.
Substitution in the second determinant and clearing denominators gives
a polynomial of bounded degree. Identical vanishing is incompatible
with a nonzero derivative at a simple root. The previous regular
coordinate argument then applies on the charts where \(F_z\ne0\).

We may assume \(\delta\ge h^{1/100}\) here, the complement being covered
by \eqref{pt:eq15} with a larger polynomial in \eqref{pt:eq14}. By \eqref{pt:eq16} and \(|s|,|t|\le
1/\delta\), the error term in \eqref{pt:eq19} is bounded by
\(C\delta^{-4} h^{4/3}\), using \(|s-t|\le C\delta^{-1}r_*\).
This error is below \(h^{1+1/10}/10\) for small \(h\).
The first two terms in the second line of \eqref{pt:eq19} are a difference of
squares of genuine solutions off the pair with input one at \(i\).
Apply Section\textasciitilde{}\ref{pt:local} there with \(B=100\), and fix its pivot radius \(m'\) once.
Write \(T=\max_z|F_z|/h\) over the exterior sites within this radius.
If \(T<h^{1/10}\), the test at level \(2h^{1/10}\) applies and the
cost is \(O(\delta^{-1}h^2)\) by \eqref{pt:eq15}, omitting the crude pivot from
that local test. For \(T\ge h^{1/10}\) choose a maximizing \(z\) and
apply \eqref{pt:eq20}. On \(u/2\le T<u\), \(u\le 1/2\), the integrated density
factors at the three omitted sites, with the required event included,
give an upper factor \(C u^{100}\) by \eqref{pt:eq5} at level \(2u\), omitting
\(i,j,z\). Here and in \eqref{pt:eq15} the local solution test is applied to
solutions at the fixed energies regardless of how their boundary
data were obtained. Large omitted potential values are paid for
by their density factors.

For use alongside this dyadic estimate we now show that
\(M_o>h^{-\lambda}\) forces a rare event even after removing \(i,j,z\),
on visible opposite solutions. Let \(R'_a\) denote the inverse after
all three deletions, and \(K_a\) the three-site Schur matrix.
With probability at least \(1-C h^{c}\) off these three sites, the
following tests hold for a sufficiently small fixed \(\epsilon>0\).
All weighted norms of the columns of \((R'_a)^p\) from neighbors of
the three sites, for \(a,p\in\{1,2\}\), are at most \(h^{-\epsilon}\).
Also
\setcounter{equation}{20}
\begin{equation}\label{pt:eq21}
|(K_1)_{zi}|\ge h^\epsilon.
\end{equation}
The first statement follows from Section\textasciitilde{}\ref{pt:finite}. For the second, join \(z\) to
\(i\) by a shortest path avoiding \(j\), of bounded length since \(d\ge2\)
and the sites are in the bulk. In the graph with \(j\) removed include
that path and all its neighbors in a fixed bounded set \(W\). Eliminate
its exterior first. The path has no chords and no couplings to the
eliminated part. In the endpoint cofactor of this Schur matrix the
coefficient of the product of the potentials of \(W\) off the path
is \(\pm1\) (the endpoint cofactor on the path). This is a polynomial
in these boundedly many potentials, even with all path potentials
fixed. The denominator expressing the effective off-diagonal is
the determinant on \(W\) with the endpoints removed, by eliminating
those inner variables. It has polynomial tails by \eqref{pt:eq3}, the fixed
size and the moment hypothesis. The polynomial estimate of Section\textasciitilde{}\ref{pt:local},
normalizing by a coefficient of size at least one and truncating
large potentials, proves \eqref{pt:eq21} except with probability \(C h^c\).
The effective off-diagonal is independent of both endpoint potentials,
as required.

Suppose \eqref{pt:eq21} and the column tests hold. If
\(|(K_1)_{zz}|\le h^{3\epsilon}\), then
\(\|(K_1-K_2)\|\le C h^{1-2\epsilon}\) by the two-energy identity,
and the \(z\) rows on both eigenvectors imply
\[
 \|((K_1)_{zi},(K_1)_{zj})(c_1,c_2)\|\le C h^{3\epsilon}.
\]
Inverting gives a contradiction to \eqref{pt:eq21} when
\(\delta\ge h^{\epsilon}\) and \(h\) is small. Both \(zz\) denominators
are consequently bounded below by \(h^{3\epsilon}/2\).
This implies \(M_o\le C h^{-C_5\epsilon}\) for an absolute fixed
\(C_5\) in the bounds, provided the weighted columns from the far
endpoint are estimated with their own exponential weights.
Explicitly Schur inversion adds to \(0\oplus R'_a\) (in the \(z\) and
remaining coordinates) the rank-one matrix
\(ff^*/(K_a)_{zz}\) where \(f=(1,-R'_a\Gamma_z')\) and \(\Gamma_z'\)
is hopping from \(z\) to the deletion. For a column from \(x=i,j\) the
coefficient \(\langle f,\Gamma_x\rangle\) is at most
\(C h^{-\epsilon}e^{-\eta|x-z|}\). In the square of the inverse
the analogous coefficient with \(R'_a\) inserted is bounded by
\(C h^{-2\epsilon} e^{-\eta|x-z|}\) using the second powers or
weighted Cauchy--Schwarz. The columns \(f,(0\oplus R'_a)f\) have
weighted norms centered at \(z\) at most \(C h^{-\epsilon}\).
The change of center is therefore paid for, and \(C_5=20\) suffices.
Choose \(\epsilon<\lambda/40\), also below \(1/100\).
This contradicts \(M_o>h^{-\lambda}\). For smaller \(\delta\) than
\(h^\epsilon\) we may always enlarge the polynomial in \eqref{pt:eq14} by \eqref{pt:eq15}.

We have proved the additional factor \(C h^c\) off the three sites
for each of finitely many possible \(z\), with a positive exponent
depending on the already fixed radius. Now integrate \eqref{pt:eq20}.
By \eqref{pt:eq16}, \(|t/s|\le2\) and the length \(O(1/\delta)\) of the allowed
\(s\) set, the cost on \(u/2\le T<u\) is at most
\[
 C\delta^{-3}u^{-1}\min(u^{100},h^c).
\]
For \(T\ge 1/4\) use the bound \(C\delta^{-3} h^c\) directly. Sum the
dyadic estimates by taking the geometric mean in the minimum.
This proves \eqref{pt:eq14}, without any requirement that \(c\) exceed a prescribed
exponent and without assuming independence after choosing a root.

\subsection{Removing visibility and summing}\label{pt:bulk}

In the finite cube the velocity measure per site divided by \(h^2\)
has the dipole density, since \(v_{\beta\alpha}=ih X_{\beta\alpha}\).
By orthogonality
\[
 |X_{\beta\alpha}|^2=-\sum_{i<j}(i_1-j_1)^2
              \alpha_i\beta_i\alpha_j\beta_j ,
\]
where \(<\) is any ordering. Use only opposite pairs for an upper bound.
Here we justify restricting to distances \(O(L)\) and passing from
visibility to this entire sum.

Choose a site \(x\) maximizing \(p_x\) for each transition. Apply the crude
pivot argument of \eqref{pt:eq15} there, including at boundary sites. For the
maximizing crude pivot \(z\), put \(T=J_{xz}/p_x^2\). Since
\(p_z/p_x\le1\), the two squared ratios of coordinates at \(z\) to those
at \(x\) are at most \(1+T\) (their product is at most one and their
difference in modulus is \(T\)). By solving the eigenvector equations
on the deletion of \(x,z\) we obtain, for some random \(K\ge1\) with
uniform polynomial tails on the variables off \(x,z\),
\setcounter{equation}{21}
\begin{equation}\label{pt:eq22}
p_y/p_x\le \min\{1,C(1+T)K^2 e^{-2\eta|y-x|}\}.
\end{equation}
Indeed \(K\) can be taken as two plus the sum of the weighted deletion
column norms at both energies from the boundedly many neighbors of the
two sites, with a fixed factor for shifting centers. The normalized
eigenvectors themselves have weighted norms centered at \(x\) at most
\(C K\), using the unscaled coordinates of modulus at most one.

For each triple \(x,i,j\) the pair cost with the specified maximizing \(x\)
is bounded by
\setcounter{equation}{22}
\begin{equation}\label{pt:eq23}
C h^{-1} e^{-c\max(|i-x|,|j-x|)}.
\end{equation}
Use \eqref{pt:eq22} at the farther site and the coarea factor \(1/T\) for \(p_x^2\).
For \(T\ge1\) this product is at most
\(\min(1,C K^2 e^{-2\eta\max(|i-x|,|j-x|)})\), whose expectation
decays exponentially. For \(T<1\) apply the dyadic estimates of \eqref{pt:eq15}
with Cauchy--Schwarz on this bounded exponential-tail factor and the
small-derivative event. This is valid also with the omitted density
alternative there. The cost when either vector has squared mass
outside radius \(R\) of \(x\) above \(e^{-\eta R}\) is at most
\(C h^{-1} e^{-cR}\) per triple by the last bound on the vectors and
\eqref{pt:eq15}. All these estimates are uniform even at the boundary of the
outer cube since \eqref{pt:eq5} there was used without exceptional equations.

Take \(R=C_6 L\) with \(C_6\) large enough. Summing \eqref{pt:eq23} beyond radius
\(R\), with the squared distance factor, and using the mass estimate
inside this radius, costs \(O(h)\) per unit volume in the dipole density.
On the remaining triples both endpoints lie within \(R\) of \(x\) and
both vectors have the indicated mass bound. We may require \(x\) to
be at distance \(C_7 L\) from the outer boundary, with \(C_7\) sufficiently
large compared with all previous requirements, using \(C_2=2C_6\) in
Section\textasciitilde{}\ref{pt:visible}. For fixed \(h\) the discarded boundary fraction tends to zero by
\eqref{pt:eq23}, uniformly on compact sets of energies and gaps bounded away
from zero. Equivalently one can restrict all upper estimates to the
bulk plus this vanishing error.

Consider now pairs with \(\min(p_i,p_j)<h^\kappa\). Their weight is
at most \(h^\kappa\). The unweighted density of the remaining transitions
for fixed \(x\) is at most \(C(1+R)^C\), as follows. If \(P=\sum_y p_y\le1/2\)
then on the ball of radius \(R\) the Jacobians satisfy
\[
 \sum_{u,v} J_{uv}\ge
 \sum_{u,v}(|\alpha_u\beta_v|-|\beta_u\alpha_v|)^2
 \ge 2(1-e^{-\eta R})^2-2P^2.
\]
Choose a pair with Jacobian at least \(c(1+R)^{-2d}\) and sum the ordinary
two-site changes over all possible choices. If \(P>1/2\), each sign
has mass \(P/2\) by orthogonality. The omitted mass is small, so an
opposite pair \(u,v\) in the ball has both products at least
\(c(1+R)^{-d}\). Apply \eqref{pt:eq9},\eqref{pt:eq14} on that pair, dividing by the lower
bound on \(p_u p_v\), and again sum over choices. This proves the
unweighted bound. Thus the small products cost \(O(h^\kappa(1+L)^C)\)
in the dipole density after summing per volume, with the squared
distances.

For the remaining pairs use \eqref{pt:eq14} with \(\delta=h^\kappa\), choosing
\(\kappa>0\) small enough that the right side there is \(O(h^{c/2})\).
The number of pairs per unit volume is \(O((1+L)^d)\) and the squared
distance is \(O((1+L)^2)\). All exceptional costs are thus bounded.
The regular estimate \eqref{pt:eq9} requires no visibility and no maximizing-site
multiplicity. Return to the original pairs before applying it, dropping
the other restrictions. The remaining dipole density is bounded by
\setcounter{equation}{23}
\begin{equation}\label{pt:eq24}
\frac{C L^2}{|\Lambda|}\sum_{i\in\Lambda}
   \sum_{0<|j-i|\le2R,\ j\in\Lambda}
       \mathbb E (1+|D_{ij}-L|)^{-P}.
\end{equation}

For fixed energies and \(h>0\) each expectation for a fixed displacement
converges in the bulk to that of the full lattice, by Section\textasciitilde{}\ref{pt:finite} and nonzero
Green entries. Bound the limit sum in \eqref{pt:eq24} by extending the displacements
to the full lattice. For integer \(n\ge0\), the number in expectation
satisfying \(|D_{ij}-L|\le n+1\) is at most
\(C(n+1)(L+n+1)^{d-1}\) by \eqref{eq:shellmain} at energy \(E\) with a uniform constant
on compact intervals. Its hypotheses follow from Section\textasciitilde{}\ref{pt:finite}. Summing this bound
times \((1+n)^{-P}\) gives \(C L^{d-1}\). This proves the desired upper
bound on the limiting dipole density.

To make the limiting argument precise, the finite-cube velocity measures
per unit volume converge against continuous compactly supported tests
to \(M\). For products of continuous functions vanishing at infinity this
follows by strong resolvent convergence at a site tending into the bulk.
Indeed recenter there and decouple the outer complement, leaving its
diagonal. The bounded hopping converges strongly and the resolvent
identity applies on the common diagonal domain. The clipped finite
velocities extended by zero also converge strongly and are uniformly
bounded. Uniform approximation by the resolvent algebra gives strong
convergence for the functional calculus, hence the diagonal expectations
converge by bounded convergence. Cyclicity for the finite trace and
the covariant trace \(\mathbb E A_{00}\) identifies the limit with the
stated \(M\) (expand the product and translate, using Cauchy--Schwarz).
Uniform mass bounds give the result for general compactly supported
continuous tests by approximation with sums of products.
Use nonnegative tests away from the diagonal to divide by \(h^2\).
On each such compact set with sufficiently small gaps, the bounds
above and \eqref{pt:eq24} are uniformly bounded, and the boundary error tends to
zero. Integrating and passing to the limit proves the upper inequality
in \eqref{eq:point-order} as a measure inequality. The finite coarea formulas need only
hold almost everywhere, simultaneously for the countable sequence of
cubes. The argument gives absolute continuity with the stated almost
everywhere bounds, with no assumption on a preexisting density.

\subsection{A continuous representative away from zero frequency}\label{pt:continuous}

In fact there is a continuous representative of the density of \(M\)
on each compact-energy open region \(0<E'-E<h_0\), so \eqref{eq:point-order} holds there
pointwise. This argument passes through the finite formulas along
regular energy pairs. We include the treatment of bounded measurable densities.

Fix two distinct sites \(i,j\) with fixed displacement, moving into the
bulk. Use the signed weight \(-\alpha_i\beta_i\alpha_j\beta_j\) for the
dipole density. Split it between \(x=i,j\) in proportions
\(p_x^2/(p_i^2+p_j^2)\) and then among \(z\) within the fixed radius of
\eqref{pt:eq15} from \(x\), \(z\ne x\), in proportions
\(J_{xz}^2/\sum_w J_{xw}^2\) for the same radius. Use the \(x,z\) change
of variables for that summand. The absolute coarea factor apart from
densities is bounded by
\[
 \frac{p_i p_j}{p_i^2+p_j^2}\,
 \frac{J_{xz}/p_x^2}{\sum_w (J_{xw}/p_x^2)^2}
 \le 1/T_x.
\]
The integrated contribution from \(T_x<h t\) is \(O(t^2/h)\), uniformly,
by the same dyadic argument as \eqref{pt:eq15} with \(x,z\) omitted. In particular
there is uniform integrability at gaps bounded away from zero.
For the entire signed pair estimate, summing \eqref{pt:eq23} over maximizing
sites gives a bound on absolute contributions \(C h^{-1}e^{-c|i-j|}\)
for almost every energy pair. This suffices for the sum over
displacements.

Consider any sequence of regular energy pairs with a limit of positive
gap in the open region, and bulk distance tending to infinity. Couple
the exterior as a restriction of the same iid full environment.
In the two-site elimination of \(x,z\), the exterior columns and Schur
data converge in probability by Section\textasciitilde{}\ref{pt:finite} and finite-volume continuity at
fixed deterministic energies. Indeed approximate first at a fixed
large radius, use continuity on the approximation where nonsingular,
and let the radius grow. In the limiting data the off-diagonals \(k,l\)
are nonzero almost surely by the path proof of \eqref{pt:eq21}, now for the
two-site deletion without a third removed site. Both \(a,b\) and
both determinants \(ab-(k\pm l)^2/h^2\) are nonzero almost surely.
To check this for either determinant apply the unweighted small
eigenvalue estimate following \eqref{pt:eq17} to \(A\) or to \(C_0\). For \(C_0\)
both input vectors in \eqref{pt:eq7} are \(c\) and the argument using \eqref{pt:eq5} still
applies. Its simple eigenvalue assumption holds almost surely since
\(a-b\) is a nonzero rational function. Indeed take a neighbor of \(x\)
which is not \(z\) or a neighbor of \(z\) (in bulk such a site always
exists), send the other exterior potentials to infinity and vary
this one potential. The two diagonal differences then have different
dependences. For the scalar \(a\) or \(b\) use \eqref{pt:eq7} with the corresponding
basis vector at both energies, and the same one-variable degree
bound. These estimates pass to the limit by convergence in probability.

Eliminating \(v_0\) from the pair equations gives
\[
 hb u^2-(h^2ab+k^2-l^2)u+ha k^2=0.
\]
The discriminant is the product of the two determinants just discussed
times \(h^4\). It follows that almost surely the root count is stable
under small perturbations of limiting data. When real, the two roots,
the corresponding site potentials, the normalized eigenvectors up
to sign, and all coordinates in the splitting converge in probability
under the coupling. Indeed the two null vectors of the Schur matrices
have nonzero coordinates at both sites, and the exterior extensions
give the vectors via norm-continuous formulas. The limiting \(J_{xz}\)
is nonzero by the same discriminant identity in \eqref{pt:eq6}, valid in absolute
value for either sign of the products. Thus all coarea factors without
the density factors converge. One can set each expression to zero when
there are no real roots.

For continuous \(\rho\) this already proves convergence of each expected
summand by uniform integrability. For a bounded measurable version,
we justify the two omitted density evaluations as well. At a limiting
root, almost surely some \(y\notin\{x,z\}\) at bounded distance from
\(z\) satisfies \(J_{yz}>0\), and likewise some \(y'\) near \(x\) satisfies
\(J_{y'x}>0\). Indeed normalize the two solutions by their values at \(z\)
and apply Section\textasciitilde{}\ref{pt:local} with \(x,z\) exceptional and their variables omitted. The
limiting prescribed values are finite, so as the test parameter decreases
to zero the omission condition holds eventually. The probability
bound tending to zero excludes simultaneous equality on the tested
sites. Apply the same argument at \(x\).

Consequently, at the expense of arbitrarily small loss in probability
we can restrict real roots to bounded site potentials and
\(J_{xz}\) and one each of \(J_{yz},J_{y'x}\) bounded below by a fixed
positive constant. The same holds in finite boxes along the sequence
by convergence in probability. On this restriction the derivative
of the solved value \(V_x^*\) in \(V_y\) has modulus \(J_{yz}/J_{xz}\)
by the implicit function theorem, bounded below. For any prescribed
\(V_x^*\) the two energy equations in \(V_y,V_z\) are bilinear, hence
have at most two regular solutions. This also follows when a Schur
denominator vanishes, by using the full characteristic polynomials.
In detail write the equations as \(A(u)v+B(u)=C(u)v+D(u)=0\) with
affine coefficients. At a regular solution at least one of \(A,C\)
is nonzero and \(AD-BC\) has a simple zero there. The same argument
applies with \(V_z^*\) and \(y'\) in the other coordinate.
Thus the restricted marginals of the solved values are bounded by
a constant times Lebesgue measure, by one-variable change of variables
and a finite sum over possible \(y,y'\). This bound concerns the original
exterior product law before including the density factors or the
coarea weight.

For any open set the limiting real-root marginal is therefore bounded
by this same multiple of its length plus the arbitrarily small loss,
by weak convergence. In particular it is absolutely continuous (apply
the estimate to open covers of a null set). Approximate \(\rho\) on
bounded intervals by bounded continuous functions in \(L^1\) with the
same supremum bound. The preceding estimates control the approximation
error in probability along the finite sequence, and absolute continuity
controls it at the limit. Let the compact interval grow and the loss
decrease. This proves convergence in probability of the two bounded
density factors. Uniform integrability of the weighted expression now
gives convergence of the expected summand for the original \(\rho\).

We have obtained a bulk limit for fixed displacement along every
regular sequence of energies approaching any given point of the
open region. The value is computed from the full exterior data at that
point, independent of the sequence. It is continuous by diagonal
approximation (approximate each value in a converging sequence by
a regular finite-box value at energy distance tending to zero and with
bulk distance tending to infinity). The exponential bound from \eqref{pt:eq23}
passes to the limit by approaching along the full-measure set. Thus
summing the signed pair limits with half the squared displacement
in the first coordinate over all nonzero displacements converges
locally uniformly. The result is the density of \(M/h^2\) by the weak
limit in Section\textasciitilde{}\ref{pt:bulk}, bounded convergence for the bulk averages, and \eqref{pt:eq23} for
the displacement tails. Continuity promotes the measure bounds of
\eqref{eq:point-order} to pointwise bounds for this representative. Integrating it over
\(F-h<E\le F\) and multiplying by \(\pi/h\) gives a continuous density for
\(\Sigma_F\) at small positive frequencies with the asserted pointwise
two-sided order, under the respective hypotheses.

\section{The coefficient in dimension two}\label{sec:planar}

\subsection{Density of states and the decay norm}\label{pl:setup}

Work first with Gaussian site disorder in dimension two under the
strong-disorder condition. For the neighbor column \(\Gamma_x\) from
\(x\), let \(R^{(x)}_E\) be the real inverse on its deletion and
\(U_x=E+\langle\Gamma_x,R^{(x)}_E\Gamma_x\rangle\). We use
\[
 n(E)=\mathbb E\rho(U_0), \qquad
 A(E)=\int_{\mu_E(x)\le 1}x_1^2\,dx .
\]
The Green function appearing in \(U_x\) is at the fixed energy \(E\).
The equality \(U_x=V_x-G_E(x,x)^{-1}\) follows by scalar Schur
elimination.
The DOS formula for \(n\) follows by averaging the imaginary part of
the diagonal resolvent at \(E+i\epsilon\) in \(V_0\) first. The shift
converges to the real deletion expression by spectral calculus and
the existence of the inverse column, so bounded continuous \(\rho\)
gives the formula by the Poisson approximation to the identity and
dominated convergence after energy testing. The same local convergence
argument as Section\textasciitilde{}\ref{pt:continuous} shows continuity of \(n\), and \(n>0\) here.
The norms are uniformly equivalent to Euclidean distance on compact
energy intervals and continuous in \(E\). Indeed the expectation of
\(D_y\) for each fixed \(y\ne0\) is continuous by convergence in probability
and the uniform second moments in \eqref{eq:moments}, and Section\textasciitilde{}\ref{sec:shell} gives uniform
\(o(r)\) bias from \(\mu_E\) at distance \(r\). Approximate the unit sphere
by finitely many lattice directions and use the uniform Lipschitz bound.

The new issue is the limiting law of fixed-width log shells. First
the parallel-volume argument gives the leading term on growing windows.
We then prove translation invariance in the limit for fixed-width
windows by using the logarithms of absolute Green column entries as
coordinates. A random selection of edges on which the change must be
constant permits a bound on the second derivative of the density even
near poles and zeros. The energy of the logarithmic radial function
tends to zero in dimension two. Finally the regular-part estimate in
Section\textasciitilde{}\ref{pt:regular} permits the coarea calculation down to the threshold.

\subsection{Mesoscopic shell volumes}\label{pl:growing}

For a bounded nonnegative Lipschitz function \(g\) of compact support put
\[
 S_t(w)=\sum_{y} g(y/T)\mathbb P(|D_y-t|\le w),\qquad
 b_E(g)=\left.\frac{d}{dr}\int_{\mu_E(x)\le r}g(x)\,dx\right|_{r=1}.
\]
Set \(D_0=0\) as in the shell estimates. The derivative is continuous in the parameters
by polar integration. We claim
\setcounter{equation}{1}
\begin{equation}\label{pl:eq2}
S_T(w)/(2w T) - b_E(g)\longrightarrow0
   \quad(w\to\infty,\ w=o(T)).
\end{equation}
The same conclusion with an inner limsup of absolute error holds by first letting \(T\) tend
to infinity at fixed sufficiently large \(w\) and then \(w\to\infty\).
Throughout this proof the bounds also apply along sequences \(E\to E_0\)
in the compact interval.

Here are details of the extension of Section\textasciitilde{}\ref{sec:shell}. For \(|t-T|\le2w\),
\(w_0\le w<T^{.96}\), put \(R=w^{1.02}\), \(e=10R^{.95}\) and take seeds
\(D_z\le t-R\). Write \(P_r\) for their closed \(\mu_E\)-parallel set of
radius \(r\) in the plane. Compare its increments to \(D\) shells after
assigning points to unit lattice cubes. On successful local tests of
Section\textasciitilde{}\ref{sec:shell} at \(y\) one has, for \(r\) between \(R-5w\) and \(R+5w\), the
following implications for each point \(u\) in the cube at \(y\):
\setcounter{equation}{2}
\begin{equation}\label{pl:eq3}
u\in P_{r-e}\Rightarrow D_y<t-R+r,\qquad
 D_y\le t-R+r\Rightarrow u\in P_{r+e}.
\end{equation}
The first follows from the forward inequality at a nearby seed.
For the second take the cut about \(y\) of radius \(r+5R^{.95}\) unless
the origin itself is near enough, and use \eqref{eq:cut} and the lower
distance test on its boundary as in \eqref{eq:volume1}. All margins in that
proof apply unchanged since \(r=R+O(w)\) and the unit-cube displacement
is bounded. Failed tests falling on any compared interval cost
\(O_N(R^{-N}T)\) in expectation by \eqref{eq:badtests}, \eqref{eq:shellmain}. For points of an
increment of parallel sets use the same first successful larger
dyadic test as in the proof of \eqref{eq:volume1}, since these points are
outside the seed set by distance at least \(R-6w\) and within \(2R\) of
a seed. Thus the statement applies also to errors for the unweighted
parallel volumes. All unweighted increments below have expected size
\(O(wT)\) by this comparison enlarged on each side by \(e\) and \eqref{eq:shellmain}.

For upper comparison use the parallel interval
\([R-w-e,R+w+e]\) containing the shell up to errors, and the longer
interval with the same end and length \(4w-2e\) contained in the
shell of center \(t-w+2e\) and radius \(2w\), up to errors. For lower
comparison use \([R-w+e,R+w-e]\) contained in the shell, and the
longer interval starting there of length \(4w+2e\), which contains
the shell of center \(t+w+2e\) and radius \(2w\). Formula \eqref{pl:eq3} verifies
these inclusions up to immaterial interval endpoints. Give parallel
volumes weight \(g(u/T)\). The change from unit cubes costs \(O(w)\).
On each assigned ray of the nearest-seed partition of Section\textasciitilde{}\ref{sec:shell} freeze
the weight at the start of the longer interval. The error is at most
\(C_g w/T\) times the unweighted longer increment, since radii along
that ray change by \(O(w)\). The frozen weight is nonnegative, so the
monotone radial estimate there applies to the final interval for
an upper bound and the initial interval for a lower bound. Explicitly,
the occupied radii on each ray form an initial segment, and volume
density is proportional to radius. The ratio of largest to smallest
radius on these intervals is \(1+O(w/R)\). We obtain for \(S_t(w)/(2wT)\)
an upper bound by \(S_{t-w+2e}(2w)/(4wT)\) and a lower bound by
\(S_{t+w+2e}(2w)/(4wT)\), each up to additive
\(C_g(w^{-.02}+w/T)\) by the unweighted estimates.

In either iteration the new center remains within twice the new
width of \(T\). Stop when the width reaches \(T^{.96}\), with total
additive error \(O_g(w^{-.02}+T^{-.04})\). At these terminal widths
\eqref{eq:homog} and the lattice-cube comparison give \(b_E(g)+o(1)\) uniformly
at the allowed centers, since the distance tolerance \(O(T^{.95})\)
is negligible and the scaled radii tend to one. This also handles
larger widths \(o(T)\) directly. This proves both versions of \eqref{pl:eq2}.

\subsection{Rare large connected sets}\label{pl:clusters}

We work first on finite cubes about zero. Write \(u=G_E\delta_0\) and
fix a target \(y\ne0\). Expectations under weight
\(Y=(1+|D_y-T|)^{-P}\) divided by \(\mathbb E Y\) are denoted by
\(\mathbb E_Y\), with \(P\) as in \eqref{pt:eq9}. The conditional transfer
estimate \eqref{pt:eq10} holds with any center \(T\). In particular a rare
event of conditional probability \(q\) after allowing \(n\) specified sites
has probability at most \(C(1+n)^C\sqrt q\) under this law.
All estimates below are uniform in \(y,T\) and the outer cube.
We work in a fixed annulus about zero well inside the cube.

Call a site potentially bad if at least one of
\setcounter{equation}{3}
\begin{equation}\label{pl:eq4}
|V_x|>H,\qquad \|G_E\delta_x\|>H,\qquad
 \max_{a\sim x}|u_a/u_x|>K
\end{equation}
holds. For sufficiently large fixed thresholds \(H,K\), in that order,
the connected components of the potentially bad sites with connection
distance at most two have exponentially decaying radius tails under
\(\mathbb P_Y\), uniformly from every fixed starting site. We include a
proof since ratios of a common solution need not be independent.

First designate as exceptional all sites where either of the first two conditions
holds or where a stronger test fails. Require weighted
inverse column norm from \(x\) at most \(H\) (at some fixed small rate
\(\eta\)), all diagonal entries at neighboring sites at most \(H\) in
modulus, and \(|G_E(x,a)|\ge H^{-1}\) for every neighbor \(a\).
A failure of any of these tests is covered by a union of events
at radii \(r=2^j r_0\), \(j\ge0\), supported within \(C r\) of \(x\),
of probabilities at most \(C e^{-cr}\), where \(r_0\) can be made
arbitrarily large. Indeed take \(H=e^{c' r_0}\) with sufficiently
small fixed \(c'>0\). Use the approximations of Section\textasciitilde{}\ref{pt:finite} at radius
\(r_0\) with upper tests triggered above \(H/2\) and lower tests below \(2/H\), and mark later
doubling changes above \(H^{-1}2^{-j-2}\) for each entry or norm.
The small-entry estimate for a neighboring Green entry follows by
the path cofactor as in \eqref{eq:adjacent} or \eqref{pt:eq21}, with the full
determinant as denominator. Constants are uniform up to finite
approximating boxes inside the graph. Exponential approximation
probabilities and the polynomial tails give the claim.

Consider \(m\) distinct specified nonexceptional sites \(x_i\) separated
by a sufficiently large fixed distance \(S=S(H)\), and choose a neighbor
\(a_i\) at each. The event
\(|u_{x_i}/u_{a_i}|\le K^{-1}\) for all \(i\), together with nonexceptionality,
has conditional probability at most \((C H/K)^m\) given the variables
off the \(a_i\), when \(K\ge 4H^2\) and \(S\) is sufficiently large.
Indeed put \(r_i=u_{x_i}/u_{a_i}\). The Jacobian matrix in \(V_{a_j}\)
has entries
\[
 -(u_{a_j}/u_{a_i})(G_E(x_i,a_j)-r_i G_E(a_i,a_j)).
\]
The diagonal entries of the matrix inside parentheses are at least
\(1/(2H)\) in modulus. For the off-diagonal entries use exponential
decay from \(x_i\) for the first term. For the second we also require
the weighted column bound \(H\) from each neighbor \(a_i\), adding it
to the preceding nonexceptionality tests from the outset.
Both off-diagonal row and column sums are then at most \(1/(4H)\)
by enlarging \(S\). Thus the absolute determinant is at least
\((4H)^{-m}\) since the row and column scaling factors cancel.
On this regular set the map to the prescribed ratios is injective.
For two configurations differing on the selected potentials write
\(u'-u=-G\operatorname{diag}(V'-V)u'\). If the ratios coincide, the
invertible matrix in parentheses annihilates the vector
\(((V'_{a_j}-V_{a_j})u'_{a_j})_j\). All coordinates used are nonzero
almost surely. This proves injectivity and the conditional bound by
change of variables. The estimate holds although the additional
nonexceptionality tests depend on the very variables being integrated.

For precision we give the counting argument combining these two
estimates. Cover a finite connected path of bad sites starting at a
specified site by the large witness balls of radii \(C r\) just described
and by radius-one balls for the remaining ratio failures. For each site use a single witness, choosing the first valid scale in case of multiple large witnesses. Select a
disjoint subfamily in decreasing radius, breaking ties by a fixed
ordering. Expanding selected balls by a fixed factor (say ten) covers
the path and makes the union connected in the sense that there is
a chain of expanded balls from start to end. One may take all balls
in the ambient lattice, even across the outer boundary. Choose a
simple such chain, and denote by \(U\) the sum of its large radii and
by \(N\) the number of small balls. A path reaching distance \(n\) gives
\(U+N\ge c n\).
For the chain of chosen witnesses the large events are independent
under the unweighted law by disjoint supports, with probability at
most \(e^{-c U}\) for large \(r_0\). The conditional-transfer bound
gives at most \(C(1+U)^C e^{-c U}\) under the weighted law with a
smaller exponent. From the small centers one may select at least
\(N/C_S\) sites mutually separated by \(S\), and assign neighbors in
at most \((2d)^N\) ways. Thus their weighted bound is at most
\(C(1+N)^C(2d)^N (CH/K)^{N/(2C_S)}\). Use the geometric mean of the
two bounds, absorbing polynomial factors into a constant and slightly
decreased exponents.

For a specified sequence of radii \(r_i'\) of the chain (unit radii
included), there are at most \(\prod_i C(1+r_i')^{2d}\) choices of
centers, since the initial ball must meet the start after expansion
and successive expanded balls intersect. The large tests have at
most a fixed number of types per radius. We may first take \(r_0\)
large and then \(K\) sufficiently large that the sum of these factors
times the large and small probability bounds per ball is less than
\(1/2\), even after inserting \(e^{c_1 r_i'}\) for small fixed \(c_1>0\).
Summing the geometric series over lengths proves the exponential
tail. Only a fixed enlargement of the annulus is needed for the
centers. Witness neighborhoods extending farther may be intersected
with the actual cube.

\subsection{Translation of a log shell}\label{pl:shift}

Let \(B_y\) be a bounded nonnegative continuous mark of potentials in
two fixed-radius neighborhoods of \(0,y\), given by the same function on
each pair of neighborhoods. For \(\psi\ge0\) smooth and compactly supported
on the line, we prove
\setcounter{equation}{4}
\begin{equation}\label{pl:eq5}
\mathbb E B_y\psi''(D_y-T)\ge-o_R(1)\mathbb E Y,
\end{equation}
uniformly for \(|y|>2R\), in cubes containing the annulus of radius \(R\)
with a margin, and on the full lattice. The error may depend on \(\psi\)
and the fixed mark. No density derivative of the mark is needed.

Attach binary labels at sites \(x\) of \(R^{1/4}-2<|x|<R+2\). Conditionally
on the sample they are independent. The probability of label good is a
smooth cutoff \(p_x\), equal to one if none of \eqref{pl:eq4} holds and zero if any
threshold in \eqref{pl:eq4} is exceeded by a factor two. Take a product of squared
cosines of smooth angles in \([0,\pi/2]\), constant outside the transition
intervals, using arguments \(V_x\), each \(u_a/u_x\) and \(\|G\delta_x\|^2\)
with the corresponding squared thresholds for this last argument.
Take the angle increasing strictly on each transition in absolute
value. Thus first and second partial derivatives are bounded, and
each squared first derivative divided by \(p_x(1-p_x)\) is bounded
where defined, by the product rule.

For a fixed assignment take the graph containing all edges incident
to any site labeled bad. On each of its components choose a constant
\(f\) as follows. On components meeting \(|x|\le R^{1/4}\) take zero,
and on components meeting \(|x|\ge R\) take one. If both happen for
some component, call this failure and put \(f\equiv0\) everywhere.
Otherwise on each remaining component take the value at any fixed
representative of
\[
 f_0(x)=\left[\frac{\log(|x|/R^{1/4})}{(3/4)\log R}\right]_0^1 ,
\]
with clipping to \([0,1]\), zero at the origin. Include isolated vertices
as singleton components. The values of \(f\) are fixed numbers for each
assignment. Put \(d_x=\max_{a\sim x}|f_a-f_x|\).
Whenever \(d_x>0\), \(x\) is in the annulus and is labeled good.

All components just used are contained in the components obtained
by declaring every potentially bad site in the annulus bad. Let
\(D_x^*\) be the maximum diameter of these larger components meeting
\(x\) or a neighbor (zero for singletons). By Section\textasciitilde{}\ref{pl:clusters} this has a uniform
exponential tail under \(\mathbb P_Y\), since an edge component with
large diameter gives a path of potentially bad sites with connection
distance at most two. The failure probability is at most \(C R^2 e^{-cR}\)
under that law by a union bound. Uniformly for all assignments of
positive conditional probability,
\setcounter{equation}{5}
\begin{equation}\label{pl:eq6}
d_x\le d_x^*:=1_{R^{1/4}-2<|x|<R+2}
 \min\left(1,\frac{C(1+D_x^*)^2}{(1+|x|)\log R}\right).
\end{equation}
Indeed the values used at neighbors come from points of distance
at most \(1+D_x^*\), including a point where \(f_0\) is constant on
a clipped zone if required. When this distance is small relative
to \(|x|\), use the derivative of the log. Otherwise the right side
is one for large \(R\). In particular
\setcounter{equation}{6}
\begin{equation}\label{pl:eq7}
\sum_x (\mathbb E_Y (d_x^*)^4)^{1/2}\le C/\log R,
\end{equation}
by the planar harmonic sum. This is the dimension-dependent gain.

We justify \eqref{pl:eq5} by a change of coordinates for the entire finite cube.
Split into the signs of the nonzero \(u_x\) and write \(q_x=\log|u_x|\).
The inverse change is given by
\[
 V_x=E+1_{x=0}/u_x-\sum_{a\sim x}u_a/u_x.
\]
Its derivative matrix is \(-\operatorname{diag}(1/u)(H-E)
\operatorname{diag}(u)\) by differentiating the column equation.
It is bijective between the regular sign domain and the set of
potentials with these signs, since any regular column is unique.
The singular determinant and zero-coordinate configurations have
zero original probability. In these coordinates \(D_y=-q_y\).
Given a fixed label assignment the unnormalized density is
\setcounter{equation}{7}
\begin{equation}\label{pl:eq8}
W=|\det(H-E)|\prod_x\rho(V_x)\prod_{x\text{ labeled}} p_x^{\rm label},
\end{equation}
where \(p_x^{\rm label}\) denotes \(p_x\) or \(1-p_x\) as appropriate.
Take two directional derivatives along the constant vector \(f\).
The mark is constant along this direction for sufficiently large \(R\).
We use
\setcounter{equation}{8}
\begin{equation}\label{pl:eq9}
\int B_y f_y^2\psi''(-q_y-T)W\,dq
   \ \ge\ \int B_y\psi(-q_y-T)(\partial_f^2\log W) W\,dq.
\end{equation}
The omitted term is the nonnegative square of the first log derivative.
We give boundary details after the estimates.

Write dots for these derivatives. On the positive-density set, at any
active site (\(d_x>0\)) we have \(|V_x|,\|G\delta_x\|\le 2H\) and all
ratios there are at most \(2K\) in modulus. The column equation shows
\(|\dot V_x|\le C d_x\), \(|\ddot V_x|\le C d_x^2\), also true at inactive
sites by constancy. The second derivative of the Gaussian log density
is therefore bounded absolutely by \(C\sum_x d_x^2\). For the determinant
it equals
\[
 \sum_x G_{xx}\ddot V_x-\sum_{x,l} G_{xl}^2\dot V_x\dot V_l .
\]
The same bound follows by summing each active row in squares.

We next bound the sum of the label contributions to \eqref{pl:eq9}, averaged over
the assignments with their original conditional probabilities. At
site \(x\) put \(g_x=G\delta_x\), \(b_x=\|g_x\|^2\). At transition sites
where derivatives of the probability can occur, all cutoff arguments
are bounded and \(\|g_x\|\le 2H\). A ratio has first and second
derivatives bounded by \(C d_x\) and \(C d_x^2\) there. For the norm
argument use
\[
 \dot g_x=-\sum_l G_{lx}\dot V_l g_l,\qquad
 \ddot g_x=2\sum_{l,k}G_{lk}G_{kx}\dot V_l\dot V_k g_l
               -\sum_l G_{lx}\ddot V_l g_l .
\]
Put \(a_{xl}=\min(|G_{xl}|,2H)\), and \(e_l=d_l^*\). On the terms
that occur, each entry in these sums is bounded by the corresponding
\(a\) since \(l,k\) with nonzero derivatives are active. Thus
\setcounter{equation}{9}
\begin{equation}\label{pl:eq10}
|\dot b_x|^2+|\ddot b_x|
 \le C\left[
   (\sum_l a_{xl}e_l)^2+\sum_l a_{xl}e_l^2+
               \sum_{l,k} a_{lk} a_{kx}e_l e_k\right].
\end{equation}
By the cutoff derivative bounds and \eqref{pl:eq10}, the absolute value of the
second derivative of \(\log p_x^{\rm label}\), multiplied by
\(p_x^{\rm label}\), is bounded by \(C\) times the bracket plus
\(C e_x^2\). Indeed \(p\partial^2\log p=\partial^2 p-(\partial p)^2/p\).
The upper bound is independent of the assignment because the larger
components were used. It applies also when the actual cutoff is locally
constant, with zero contribution. Summing the other label probabilities
and then both choices at \(x\) loses only a factor two.

We have \(\mathbb E_Y a_{xl}^2\le C e^{-c|x-l|}\).
For example take the exponential column mark in Section\textasciitilde{}\ref{pt:regular} centered
at \(x\) and apply \eqref{pl:eq11} there (the same approximation proof for a
single site uniformly in \(x\)), and truncate at \(2H\). Hence the
\(\mathbb E_Y\) expectation of the sum over \(x\) of \eqref{pl:eq10} and \(e_x^2\)
is \(O(1/\log R)\). In detail apply Cauchy--Schwarz to separate each
product of one or two \(a\) factors from the \(e\) factors. Boundedness
and another Cauchy--Schwarz give exponential decay in the sum of the
edge lengths of the \(a\) factors. The remaining factor is bounded
by a sum of \((\mathbb E_Y e_l^4)^{1/2}\) over its one or two indices.
Sum the exponentially decaying kernels and use \eqref{pl:eq7}. This proves
the needed bound on the integrated right side of \eqref{pl:eq9}, since
\(\psi(D_y-T)\le C_\psi Y\).

Here are details justifying the integrations in \eqref{pl:eq9}. For a fixed finite
cube and assignment, along lines in direction \(f\) restrict to open
intervals where \eqref{pl:eq8} is positive and the determinant nonzero. On each
such interval the first derivative of the log determinant is bounded
by \(C|\Lambda|\) since \(\dot V\) is supported on active sites. Thus
a finite endpoint cannot have determinant zero, by the log Lipschitz
bound and continuity in \(q\). At any other finite endpoint \(W\) and its
first derivative vanish by the smooth nonnegative cutoff. Compactly
supported tests along each line admit two integrations by parts on
these intervals, with no boundary term. The sum is justified first
on compact support, where the second derivative lower bound has
integrable negative part, by the displayed bounds or by summing
over assignments. One can take smooth spatial cutoffs in \(q\) tending
to one, with first and second directional derivatives uniformly bounded
and tending to zero for the fixed finite cube. The left hand side
converges by integrability of \(W\), including the cutoff derivatives.
The negative part on the right is integrable by the preceding estimates.
Thus the inequality follows by Fatou or by passing the lower bound
itself to the limit. For \(f=0\) it is automatic. The marked potentials
near the endpoints are constant on each such line, even if \(B_y\) is
only measurable.

Summing \eqref{pl:eq9} over signs and assignments, the left side is the desired
expression except for failures where \(f_y=0\). Their cost is
\(O(R^2 e^{-cR})\mathbb E Y\) since \(|\psi''|\le C_\psi Y\). The right
side is bounded below by \(-C(\log R)^{-1}\mathbb E Y\). This proves
\eqref{pl:eq5} in finite cubes. For fixed \(R,y,T\) pass to the full lattice by
the Green convergence of Section\textasciitilde{}\ref{pt:finite} and bounded convergence in probability.
No infinite-volume Jacobian is used.

\subsection{Limiting marked volumes}\label{pl:marked}

For bounded continuous compactly supported \(f\) on the line, with the
fixed-radius marks of Section\textasciitilde{}\ref{pl:shift},
\setcounter{equation}{10}
\begin{equation}\label{pl:eq11}
\frac1T\sum_{y\ne0} g(y/T)\mathbb E B_y f(D_y-T)
 - b_E(g)\,\mathbb E B_{\rm ind}\int_{\mathbb R} f(a)\,da
 \longrightarrow0.
\end{equation}
Here the endpoint environments in the expectation on the right
are independent. To prove this take \(T\to\infty\), \(E\to E_0\).
The positive measures on the left before testing by \(f\) have uniformly
bounded mass on each fixed compact interval by \eqref{eq:shellmain}, hence
subsequential vague limits. Every limit has mass on any unit interval
bounded by the same constant by applying \eqref{eq:shellmain} at the shifted center
and sending \(T\to\infty\) first. Also
\setcounter{equation}{11}
\begin{equation}\label{pl:eq12}
\sum_{y\ne0}\mathbb E Y\le C T
\end{equation}
by \eqref{eq:shellmain} at \(T\) summed with the polynomial weights.
By \eqref{pl:eq5} the distributional second derivative of any limit is nonnegative:
the finitely many \(|y|\le 2R\) terms are negligible at fixed \(R\), and
then the error tends to zero as \(R\to\infty\). Convolving with any
nonnegative smooth compactly supported function thus gives a bounded
convex function on the line. It is constant. Approximate identities
show that every limit is a constant multiple of Lebesgue measure.

To find this constant, the endpoint mark factors out of long intervals
up to \(o(wT)\) error as \(w\to\infty\) after \(T\to\infty\). Here are
details to address possible correlation. Redraw the two fixed
neighborhoods independently to get \(D_y'\). At disjoint neighborhoods
\(D_y'\) is independent of \(B_y\), with the original law of \(D_y\).
The two tests for \([-w,w]\) can differ only if \(D_y-T\) lies within
\(|D_y-D_y'|\) of an endpoint. The probability of a change larger than
\(j\) is at most \(C_N(1+j)^{-N}\) conditionally on all but these
neighborhoods, by the log-redraw estimate in \eqref{pt:eq10}.
For \(j\le|D_y-D_y'|<j+1\) use the weight
\((1+|D_y-T\mp w|)^{-P}\) at that endpoint and the transfer estimate
\eqref{pt:eq10}, also valid with independent dummy variables for redraws.
This costs \(C_N(1+j)^{P-N/2}\) times the mean weight. Sum first over
\(y\) using \eqref{pl:eq12} at the shifted centers, then over \(j\), obtaining \(O(T)\)
for fixed \(w\) and \(T>2w\). Overlapping neighborhoods cost \(O(1)\).
Combine \eqref{pl:eq2} in iterated limits with the absence of atoms in the limiting
measure to identify the constant in \eqref{pl:eq11}. Linear combinations and
uniform approximation extend \eqref{pl:eq11} to signed marks and continuous
functions involving both the mark and the log coordinate on compact sets.

We detail two extensions used below. The endpoint data at \(x=0,y\) may
include the full diagonal entries, column norms \(\ell_x=\|G_E\delta_x\|\),
the site potentials and their continuous combinations wherever defined
almost surely, with truncation of tails. Indeed these data have the
local approximation property in Section\textasciitilde{}\ref{pt:finite}, hence the same approximation
under \(\mathbb P_Y\) by the telescoping proof of \eqref{pt:eq11}. Explicitly,
from a radius \(m\) approximation onward the probability under the weighted
law of any doubling increment larger than \(e^{-c'2^j m}\) at scale
\(2^j m\) is \(C e^{-c''m}\) after summing, by \eqref{pt:eq10}. The same
holds in the infinite volume by local limits or the same conditional
redraw proof. Diagonal reciprocals also have such approximations and
polynomial tails, by the one-site deletion formula, Section\textasciitilde{}\ref{sec:strong} and
Section\textasciitilde{}\ref{pt:finite} on deletions. To use an energy sequence one may replace
the finite neighborhood data at \(E\) by those at \(E_0\) outside a set
of vanishing weighted probability at fixed radius, by finite-volume
continuity and \eqref{pt:eq10}. Bounded measurable finite-data functions
can be approximated in probability by continuous functions for the
fixed law using ordinary regularity of the product probability measure,
and the approximation transfers by \eqref{pt:eq10}. This proves the
extension by \eqref{pl:eq12}. For \(\ell_x^{-1}\) one may also use
\(\ell_x\ge |G_E(x,x)|\).

Furthermore \eqref{pl:eq11} holds replacing \(D_y\) by
\setcounter{equation}{12}
\begin{equation}\label{pl:eq13}
T_y^*=D_y+\log(\ell_0\ell_y).
\end{equation}
For bounded log translations this follows by the joint limit above
and translation invariance of Lebesgue measure, using continuous cutoffs
on the marks. To remove the cutoffs note that on the translated
compact interval the unweighted test is bounded by
\(C (1+|\log\ell_0|+|\log\ell_y|)^P Y\). The log tails under the
weighted probability decay exponentially by the local estimates.
Thus \eqref{pl:eq12} controls the discarded portion uniformly. In particular
\eqref{pl:eq11} holds for \eqref{pl:eq13} with mark
\(\rho(U_0)\rho(U_y)\) where \(U_x=V_x-1/G_E(x,x)\), giving right-hand
factor \(n(E)^2\).

\subsection{Evaluation of the conductivity}\label{pl:coefficient}

We describe passage from the pointwise estimates to \eqref{eq:planar-coeff}, including the
order of the limits. Use the finite dipole densities, normalized per
site and divided by \(L^3\). All inequalities below may first be taken
at almost every pair of energies simultaneously for all cubes and a
countable sequence of cutoffs. Take the bulk limit at fixed positive
gap first, using Section\textasciitilde{}\ref{pt:continuous}. For upper bounds use the positive sum
over opposite unordered pairs as in Section\textasciitilde{}\ref{pt:bulk}, with the squared
displacement. Outside \(|y|\le C_2 L\) and on exceptional data
\(M_o>h^{-\lambda}\) its normalized cost tends to zero by Sections\textasciitilde{}\ref{pt:visible}--\ref{pt:bulk},
including the small product estimates. Boundary terms vanish in the
bulk limit by \eqref{pt:eq23}. Increase \(C_2\) if needed.

On regular data recall \(Y\) and \(M\) of Section\textasciitilde{}\ref{pt:regular}, and augment \(M\) by
\(|G_E(x,x)|^{-1}\) for both sites and by full column norms with a small
exponential weight about each site. This notation for the mark \(M\) is
local to this calculation, distinct from the velocity measure. The
weighted exponential log tails of \eqref{pt:eq11} still hold by Section\textasciitilde{}\ref{pl:marked} above.
The proof of \eqref{pt:eq13} with the augmented mark is unchanged.
Consequently the cost of \(M>K_0\) in the regular sum is bounded by
\(C K_0^{-c}\) after normalization, uniformly for large \(L\). In detail,
\eqref{pt:eq8}, \eqref{pt:eq12}, \eqref{pt:eq13} there bound the contribution from each log-mark
range \([n,n+1)\) above \(\log K_0\) by \(C e^{-cn}\mathbb E Y\) per pair,
using the interpolation following \eqref{pl:eq13}. Sum by \eqref{pl:eq12} here after the
bulk limit and the squared displacement bound \(C L^2\).
Also restricting \(|D_y-L|>W\) on regular data costs \(o_{W\to\infty}(1)\)
uniformly. Indeed the bound in \eqref{pt:eq9} may be taken with twice
the exponent \(P\) in \(Y\), and the proof restricted to that event
uses at most \(C(1+W)^{-P}\) times the estimate with exponent \(P\).
Equivalently take the corresponding pointwise inequality preceding
\eqref{pt:eq13} with twice the power before estimating with the original
\(Y\). With \(M\) and \(|D_y-L|\) bounded these tests can involve the dummy
site potentials. They are always applied after coarea on the full
exterior law extended by those independent variables.

For some fixed small \(c_0>0\) we may likewise discard \(|y|<c_0 L\).
In fact the right side of \eqref{pt:eq9} summed over this ball is \(o(L)\)
by \eqref{eq:homog}, since \(\mu_E(y)\le L/2\) there and \(P>2\).
The same reasoning discards any compact range of scaled displacements
separated from the norm sphere. For evaluating limits insert a compactly
supported nonnegative Lipschitz \(g(x)\) agreeing with \(x_1^2\) throughout
\(c_0\le|x|\le C_2\), supported on \(c_0/2\le|x|\le2 C_2\) and with
\(0\le g\le x_1^2\). The omitted or added terms are negligible by
the preceding estimates, increasing the distance constants in the pointwise estimates
as needed. Thus the squared displacement divided by \(L^2\) can be
represented by this \(g(y/L)\) and \(b_E(g)=4A(E)\) by homogeneity.

On the bounded marks at \(|y|\ge c_0 L/2\) let
\(W_x=1+\|R_1\Gamma_x\|^2\) in the notation of Section\textasciitilde{}\ref{pt:regular}, and
\[
 z=\frac{|k|}{h\sqrt{W_0 W_y}} .
\]
Then \(a=W_0+O_{K_0}(h)\), \(b=W_y+O_{K_0}(h)\), and
\((k-l)/h=O_{K_0}(e^{-c|y|})\) by the exponential weights at both sites.
The full compression has diagonals bounded away from zero and
off-diagonal exponentially small. Inverting it gives, uniformly,
\setcounter{equation}{13}
\begin{equation}\label{pl:eq14}
z=e^{L-T_y^*}(1+o(1)),\qquad U_x^o=U_x+o(1),
\end{equation}
where \(U_x^o\) is the shift subtracted from \(V_x\) in \(S_1\).
Indeed if \(P\) includes the pair coordinates and \(S_1=(P^*G_E P)^{-1}\),
then \(G_E P S_1\) consists of the two extensions of the input basis.
Each has norm \(\ell_x/|G_E(x,x)|+o(1)\), proving the formula with
\(k=-G_E(0,y)/\det(P^*G_E P)\), by the two-site Schur formula.

For \(z\) in a fixed compact subinterval of \((0,1/2)\) there are exactly
two real opposite solutions for large \(L\). Both diagonal shifts \(u,v_0\)
in Section\textasciitilde{}\ref{pt:regular} at these roots are \(O_{K_0}(h)\) by the quadratic of
Section\textasciitilde{}\ref{pt:continuous} and its swapped form. More precisely in the scaled coordinates
obtained by multiplying \(S_1/h\) on both sides by
\(\operatorname{diag}(W_0^{-1/2},W_y^{-1/2})\), its off-diagonal is
\(\pm z\) and the second scaled matrix differs by \(-I+o(1)\).
The two possible limiting diagonal values have sum one and product
\(z^2\), distinct and in \((0,1)\). This follows either from the quadratic
or from both zero determinants. The roots are separated after scaling,
and the null vectors at the two energies then give opposite signs.
Their four site amplitudes are bounded away from zero on the chosen
compact sets, by normalization of the bounded extension columns.
By \eqref{pt:eq6} the sum of coarea factors including both site densities
is uniformly
\setcounter{equation}{14}
\begin{equation}\label{pl:eq15}
\rho(U_0)\rho(U_y)\frac{2z^2}{\sqrt{1-4z^2}}+o(1).
\end{equation}
All opposite roots on the bounded marks satisfy \(z\le1/2+o(1)\)
by the inequality \(|k|+|l|\le h\sqrt{ab}\). Also \(z\) stays bounded
away from zero if \(|D_y-L|\) is bounded, by \eqref{pl:eq14}. The contribution
where \(|z-1/2|<\epsilon\) vanishes as \(h\downarrow0\) and then
\(\epsilon\downarrow0\) with fixed mark and log-shell cutoffs.
Indeed \eqref{pl:eq11},\eqref{pl:eq13},\eqref{pl:eq14} here imply vanishing normalized probability
sum by the absence of an atom in the limiting log law. \eqref{pt:eq8}, \eqref{pt:eq13}
give uniform integrability of the coarea factor on these bounded
cutoffs, by their \(u^{3/4}\) tail and \eqref{pl:eq12} here. More explicitly the
sum of terms with coarea factor larger than \(B\) is at most
\(C_{K_0,W}B^{-1/2}\) after division by \(L\), by dyadic summation.
The rest is bounded by \(B\) times the probability sum.

For clarity the signed dipole requires a lower comparison before dropping
all remaining restrictions. In a finite cube, for each transition with
at least one retained pair on the indicated compact \(z\), mark and
log-shell cutoffs and distances proportional to \(L\), its product
profile \(c_x=\alpha_x\beta_x\) is within \(o(1)\) in \(\ell^1\) of a sum
of two oppositely signed profiles localized at the two sites. Indeed
the normalized extensions of the two basis inputs at the first energy
have exponential weights bounded by \(K_0\), are asymptotically orthogonal,
and differ in \(\ell^2\) by \(O_{K_0}(h)\) from their versions at the second
energy with the same normalizers. Expand the eigenvectors in these
two columns. Products of different columns have \(\ell^1\) norm
\(O_{K_0}(e^{-c|y|})\). The coefficients of the two squares are the
two scaled site products, opposite and bounded away from zero.
The actual vectors also have uniformly bounded exponential norms about
the union of both sites. On the two balls of radius \(\sqrt L\) wrong-sign
mass is \(o(1)\). Thus equal-sign unordered products weighted by squared
distance contribute \(O(L)\) within the balls and \(o(L^2)\) across them,
with negligible remaining tails. The total equal-sign subtraction
is therefore \(o(L^2)\) per such transition.

To make this comparison relative to a positive term in the chosen
coordinate, retain for the lower bound only \(|y_1|\ge\tau L\),
\(\tau>0\), with a continuous cutoff between \(\tau\) and \(2\tau\).
Each qualifying pair contributes at least \(c_{\tau,K_0,W} L^2\)
to the full opposite sum before cutoffs, with dependence also on the
compact \(z\) range. The true dipole is thus at least \(1-o(1)\) times
the sum on any such retained subset, by nonnegativity on other
transitions. If tests depend on the dummy variables the same argument
applies whenever any admissible choice qualifies, and then to averages
of the retention weights (each at most one). This avoids any count
of transitions without a lower bound on a retained pair.

All bounded-cutoff calculations can first use continuous cutoffs and
be passed to the bulk limit at fixed regular energies by the column
convergence in Section\textasciitilde{}\ref{pt:finite}. For indicator upper estimates an arbitrarily
small enlargement suffices. To evaluate \eqref{pl:eq15}, first fix a continuous
cutoff on \(z\) supported in \((0,1/2)\). Remove mark and log restrictions
in the bounded expression after using \eqref{pl:eq14}. The cost tends to zero
as the cutoffs grow by Section\textasciitilde{}\ref{pl:marked}, since on a fixed translated compact shell
the same polynomial in log marks times \(Y\) argument used after \eqref{pl:eq13}
applies. This includes removal of \(M_o\) restrictions by the same
weighted tails. Now \eqref{pl:eq11} with \eqref{pl:eq13} gives the limit of this expression.
For the lower bound one can first keep these fixed restrictions
through the limit inferior, bounding their loss in the bounded
expression, then increase them. For the upper bound fix an error
tolerance, remove the contributions of large marks and log deviations
by the uniform estimates, then remove the small threshold neighborhood
with the remaining cutoffs fixed. The positive bounded expression
on the remaining compact \(z\) range is at most its full limiting
integral after an arbitrarily small enlargement. Finally exhaust
\((0,1/2)\) by continuous cutoffs and let \(\tau\) decrease to zero in
the lower bound. The directional integral tends to \(4A(E)\) by
dominated convergence on the norm sphere, since \(x_1^2\) vanishes
where the direction is omitted in the limit.

There is a factor \(1/2\) for unordered pairs when summing over all
displacements. The remaining log integral is
\[
 \int_0^{1/2}\frac{2z^2}{\sqrt{1-4z^2}}\frac{dz}{z}=\frac12.
\]
Hence the coefficient is \((1/2)\,4A(E)\,n(E)^2\,(1/2)=A(E)n(E)^2\).
This proves \eqref{eq:planar-coeff} along arbitrary regular energy sequences tending into
the compact interval with gaps decreasing to zero. It gives uniform
essential asymptotics, which extend to the continuous representative
of Section\textasciitilde{}\ref{pt:continuous} by continuity of \(A,n\). Integration over the threshold
interval proves the conductivity assertion.

\section{Localization input and periodic approximation}\label{sec:periodic}

\subsection{Replacing the strong-disorder test}\label{to:input}

In the pointwise theorem one can replace the strong-disorder condition by the following full-lattice
input at energies in an open interval \(I\), with uniform estimates
on compact subintervals. At each deterministic \(E\) the real inverse
is defined on all finitely supported vectors almost surely, there is
no kernel, and for some \(C,c,\eta>0\)
\setcounter{equation}{0}
\begin{equation}\label{to:eq1}
\mathbb P(\|e^{\eta|\cdot-x|}G_E\delta_x\|>t)\le C t^{-c}
        \quad(t\ge1).
\end{equation}
Retain independence and the density and tail assumptions. The conclusions
on \(M\) hold locally in \(I\) and those on zero-temperature conductivity
use the positive-frequency measure defined in the introduction at \(F\in I\).
For the lower estimate via Section\textasciitilde{}\ref{app:resonance} it suffices that \eqref{to:eq1} holds for
powers two and three as well, together with the positive lower density
condition. In fact these power bounds already follow by the approximation
argument below. Under the exponential eigenfunction correlator hypothesis
of \eqref{eq:loc}, all these full-lattice inputs hold by Section\textasciitilde{}\ref{sec:prelim}, which also
identifies the spectral representation of the observable. The planar asymptotic has the same replacement \eqref{to:eq1} in dimension two, with the
density hypotheses of Section\textasciitilde{}\ref{to:laws} below.

We give details because \eqref{to:eq1} does not immediately imply a uniform
fractional moment estimate at the boundary of a finite Dirichlet cube.

\subsection{Periodic columns and deletions}\label{to:columns}

Take tori of odd side \(N\) tending to infinity with the periodic maximum
distance. The full-column estimate \eqref{to:eq1} transfers uniformly to these
tori with a smaller exponent. Indeed fix a site \(x\) and couple the
potential in a cube about it of radius \(\lfloor N/3\rfloor\) to the
full lattice. Cut the infinite column to the cube and extend it by
zero. Its residual for the torus equation has norm at most
\(C e^{-aN}\) outside probability \(Ce^{-aN}\) for some small \(a>0\)
by \eqref{to:eq1}, since only boundary hopping is involved. The torus inverse
norm is at most \(e^{aN/3}\) except with probability
\(C N^d e^{-aN/3}\) by scalar averaging. Consequently in a sufficiently
small exponential weight \(\eta'\) the torus column agrees with the
cut column up to \(C e^{-aN/3}\) outside probability \(C e^{-bN}\).
This gives a polynomial tail at \(1\le t\le e^{aN}\) with possibly
smaller power. At \(t>e^{aN}\) use the crude probability
\(C N^d e^{\eta' N}/t\) by scalar averaging, choosing \(\eta'<a/4\).
Enlarge constants for small sides. Thus \eqref{to:eq1} holds uniformly in \(N\).

For any fixed \(m\), the bound persists with constants depending on
\(m\) after deleting any set of at most \(m\) specified sites.
Induct by the rank-one identity
\[
 G^{(z)}(i,j)=G(i,j)-G(i,z)G(z,j)/G(z,z).
\]
All factors have polynomial tails in their corresponding weights by
the induction hypothesis, except for the diagonal reciprocal. The
reciprocal is a translated site potential plus a finite sum of inverse
entries on the further deletion. These entries have uniform polynomial
tails on every graph by elementary two-site averaging, with no
localization hypothesis. Indeed compress the inverse to a pair,
obtaining the inverse of a fixed symmetric matrix plus the two iid
diagonal potentials. On both potentials of size at most \(t^{1/4}\),
integrate in their difference and their common shift. For fixed
difference, the set of shifts placing one of two eigenvalues within
\(t^{-1}\) of zero has length at most \(4/t\). Use the density bound and
add the large-potential tails. The scalar case is even simpler.
Now use \(|i-j|\le |i-z|+|z-j|\) and multiply polynomial-tail bounds
to finish the induction. No independence of the factors is needed.
In particular a common small positive moment of all the weighted
columns is bounded, giving the counterpart of \eqref{pt:eq3}. Products of
up to three inverses on such deletions obey the same weighted estimates
by Hölder and summing exponential convolutions, as in Section\textasciitilde{}\ref{pt:finite}.

These are estimates in the original finite torus, even when a bounded
number of holes have been made. The local approximations in the density and planar arguments still hold by intersecting the torus graph with a box of
radius \(r\) about the site. For \(r<N/4\) restrict the torus equation
and use scalar averaging for the restricted inverse norm as in Section\textasciitilde{}\ref{pt:finite},
also for products by iteration. For \(r\ge N/4\) one can take the entire
torus as approximation, which uses \(O((1+r)^d)\) variables in a ball
of radius \(2r\). Thus uniform exponential accuracy outside exponentially
small exceptional probabilities holds at every radius. In the local
tests for a neighboring inverse entry the bounded-size cofactor
argument uses only the elementary polynomial tails for an arbitrary
graph just proved. Initial approximations of weighted norms inherit
their tails at the required thresholds by comparing to the torus
with this exponential accuracy.

For fixed sites in the bulk limit these approximation bounds give
the full products and their weighted estimates as well. Couple tori
of growing side to a common lattice on cubes centered at the given
sites. At each large fixed radius the identical local approximation
makes the corresponding zero-extended columns Cauchy in probability
(in a smaller exponential weight), with errors and tails as above.
Their limits solve the successive inverse equations on all coordinates.
The absence of kernel on a finite deletion at a deterministic energy
follows by scalar spectral averaging on that graph. Thus a solution
in \(\ell^2\) is uniquely the spectral inverse applied to the stated
right side. Its domain condition follows also from the coordinate
equations since hopping is bounded. This proves the claim on products,
including powers two and three. The same reasoning works for sequences
of energies approaching any fixed energy, by continuity in probability
of each fixed local approximation.

\subsection{Conductivity on the torus}\label{to:velocity}

The finite dipole must respect the topology of the approximants.
Use the complex diagonal
\[
 X_N(x)=\frac{N}{2\pi i}\left(e^{2\pi i x_1/N}-1\right),\qquad
 v_N=i[H_N,X_N].
\]
The velocities have uniformly bounded norm since neighboring
differences have modulus at most one. Use the positive velocity
measure with the finite trace per unit volume of
\(P_I v_N^* P_J v_N P_I\). With real eigenvectors and their product
\(c_x=\alpha_x\beta_x\), orthogonality gives
\[
 |\langle\beta,X_N\alpha\rangle|^2
 =-\sum_{x<z} |X_N(x)-X_N(z)|^2 c_x c_z,\qquad
 |X_N(x)-X_N(z)|^2
   =\frac{N^2}{\pi^2}\sin^2(\pi(x_1-z_1)/N).
\]
The distance factor is bounded above by squared periodic displacement
and converges to the usual one at each fixed displacement. In particular
each transition still has nonnegative dipole cost. This avoids any
large wrap contribution from a real linear coordinate.

The normalized trace converges to the same full-lattice observable.
For products of test functions, the expected diagonal is independent
of the site by translation invariance of the potential law and cancellation
of the two opposite translation phases on \(v_N\) and \(v_N^*\). Recenter
at zero. Couple the centered fundamental cube to the lattice and
extend its torus hopping by decoupling the exterior, keeping the
common diagonal. The hopping converges strongly by finite support
approximation, and hence the resolvents converge strongly by the
resolvent identity. The velocities and adjoints extended by zero
converge strongly to \(v\) as well by local convergence and uniform
boundedness. The approximation argument in Section\textasciitilde{}\ref{pt:bulk} now gives the
claim.

All local neighborhoods used in Sections\textasciitilde{}\ref{pt:local}--\ref{pt:third} are ordinary lattice
neighborhoods on a sufficiently large torus at fixed energies and
gap. The generic eigenvector check in Section\textasciitilde{}\ref{pt:finite} used only graph
distance and connectivity. Localized cubes in Sections\textasciitilde{}\ref{pt:visible}--\ref{pt:third} can be lifted
to the ordinary lattice at fixed gap for \(N\) sufficiently large.
The maximum-product pivot and the signed sum in Section\textasciitilde{}\ref{pt:bulk} work with periodic
distances, whose volume growth is at most that of the lattice.
Thus one can use the finite estimates at fixed gap and then take
\(N\to\infty\) before \(h\downarrow0\), with no boundary omissions.
For testing measures on a compact subset away from the diagonal
the required lower bound on \(N\) is uniform. The continuous bulk limits
of Section\textasciitilde{}\ref{pt:continuous} use only the local convergence just proved. In the fixed-width planar shell argument the annulus is contained in a lifted cube at fixed radius
when \(N\) is large. The exceptional witness sets may be periodic balls
of arbitrary radius; the packing and chain counts use only the upper
polynomial bound on ball sizes, and disjoint balls still have independent
inputs. The shifted coordinates outside the annulus have the same
constant shift across every wrap. The logarithmic Jacobian proof is
unchanged. The comparison of signs for retained pairs in Section\textasciitilde{}\ref{pl:coefficient}
uses ordinary first-coordinate distances only on bounded multiples
of \(L\) after the thermodynamic limit. At fixed \(L\) and sufficiently
large \(N\) the chord distance there is comparable to the linear one
and converges uniformly on that range, and tails are bounded by
periodic distances. This proves the transfer.

\subsection{Site laws for the planar coefficient}\label{to:laws}

The argument of Section\textasciitilde{}\ref{sec:planar} applies under the bounded-density decay and localization hypotheses when the density is positive and \(C^2\) on
an open set \(O\) of full site probability that is a finite union of intervals. One may take
\(O\) equal to the real line or an open interval, and take \(\rho=0\)
outside it. This includes a constant box density with \(O\) its interior.
The coefficient with a possibly vanishing \(n(E)\) is an additive
asymptotic, and a positive equivalent holds where \(n(E)>0\).

First, in the cutoff argument choose a compact inner interval of \(O\)
of probability greater than \(1-e^{-r_0}\) and a slightly larger
compact interval inside \(O\). Add being outside the inner interval
to the potentially bad tests. This is another initial independent
single-site test with the stated small probability. Include in
\(p_x\) a smooth squared-cosine cutoff equal to one on the inner
interval and zero off the larger one. On the active sites the first
two derivatives of the log density are bounded, as needed in Section\textasciitilde{}\ref{pl:shift}. On inactive sites the potentials are constant along the direction
used for integration. In particular no boundary terms of the original
density appear even for the uniform law on an interval, since any
changed variable is in a compact subinterval on the positive-density
set of the assignment. The constants can depend on the chosen
intervals. More generally one can use finite unions of compact intervals
inside \(O\) with the same inner and outer nesting.

Second, the site shift \(U_x=E+\langle\Gamma_x,R^{(x)}_E\Gamma_x\rangle\)
has an absolutely continuous law at every fixed energy. To see this
condition off one neighbor \(a\) of \(x\) and eliminate it last on the
deletion of \(x\). This gives an expression \(C+B^2/(V_a-A)\) with \(B\)
the effective coupling to \(x\) after eliminating the rest. Almost
surely \(B\ne0\) by the adjacent-site cofactor argument of \eqref{pt:eq21},
or its limit established by the local estimates in Section\textasciitilde{}\ref{to:columns}. Conditional
absolute continuity follows. The diagonal Poisson averages of \(\rho\)
therefore converge at almost every such shift to the continuous
value in \(O\) or zero in the interior of its complement, and the density-of-states formula in Section\textasciitilde{}\ref{pl:setup} remains valid. Continuity
of \(n(E)\) follows by convergence in probability of the shifts and
boundedness of \(\rho\), since the shift belongs to \(O\) or to the
interior of its complement almost surely when \(O\) is an interval.
To avoid additional hypotheses on the boundary we use this assertion
for \(O\) an interval, including the line or a finite union of intervals.

Finally use continuous cutoffs on the event that each \(U_x\) lies
in a compact set of values avoiding the finitely many boundary
points. The complementary probability on any bounded log shell
is arbitrarily small after normalization by \eqref{pl:eq11} and the
absolute continuity just shown, with the shift as an endpoint mark.
On bounded marks and compact \(z\) subintervals the coarea factor is
bounded, and the changes in density arguments in \eqref{pl:eq14} and \eqref{pl:eq15}
tend uniformly to zero. This justifies those substitutions by
uniform continuity away from the boundary. The unbounded marks
and the threshold parts still have the same small contributions
by \eqref{pt:eq13} and Section\textasciitilde{}\ref{pl:coefficient}. The continuity of the off-diagonal
density in Section\textasciitilde{}\ref{pt:continuous} already allows bounded measurable site laws.
This proves the planar coefficient under the stated extension.

\subsection{Gaussian-smoothed site laws}\label{to:application}

For a bounded random variable \(Y\) and an independent standard Gaussian
\(Z\), the density of \(Y+\sigma Z\) is smooth, positive and rapidly
decaying for every \(\sigma>0\). In dimension two,
\cite[Theorem 1]{gauss} supplies the full-spectrum exponential decay
of the expected total variation of the coordinate spectral measures
and simple pure point spectrum. Their combined conclusion is
\eqref{eq:loc}. The periodic argument therefore supplies the
Gaussian-smoothed application of Corollary~\ref{cor:planar}.

\appendix

\section{Spectral preliminaries}\label{sec:prelim}

For covariant bounded operators define the trace per unit volume
\(\mathcal T(B)=\E\ip{\delta_0}{B\delta_0}\). Stationarity and
Cauchy--Schwarz imply \(\mathcal T(BC)=\mathcal T(CB)\) by summing
matrix entries over the intermediate site. In the pure point setting
there is also the identity
\begin{equation}\label{eq:trace}
 \mathcal T(B)=\E\sum_a\abs{\psi_a(0)}^2\ip{\psi_a}{B\psi_a}.
\end{equation}
To see this, expand the inner product at a site \(x\), translate
\(x\) to zero, and then sum \(\abs{\psi_a(-x)}^2\) over \(x\).
The expansion is absolutely integrable by Cauchy--Schwarz and
\(\sum_a\abs{\psi_a(0)}^2=1\).

Almost surely every eigenvector has exponential decay by
\eqref{eq:loc}. Indeed, almost surely for every \(x\) the sum over
\(y\) of the correlator with a small positive exponential weight
is finite, and for each eigenvector one can choose \(x\) with a
nonzero coefficient. Consequently \(v_{ba}=
i(e_b-e_a)\ip{\psi_b}{X\psi_a}\). With \(P_I=\mathbf 1_I(H)\)
the velocity correlation measure is the finite positive measure
\begin{align}
 M(I_1\times I_2)
 &=\E\sum_{a,b}\abs{\psi_a(0)}^2
       \mathbf 1_{I_1}(e_a)\mathbf 1_{I_2}(e_b)
       \abs{\ip{\psi_b}{v\psi_a}}^2 \notag\\
 &=\E\sum_y\abs{(P_{I_2}vP_{I_1})(0,y)}^2 .                     \label{eq:measure}
\end{align}
This follows from \eqref{eq:trace} and traciality, applied to the two
orders of the product and its adjoint. The eigenvector formula is
measurable, for example by enumerating the atoms of a positive weighted
sum of the coordinate spectral measures and projecting coordinate
vectors onto their one-dimensional eigenspaces. It is independent of
signs and of the enumeration.
The expected squared norm of \(XP_{(-\infty,F]}\delta_0\) is
finite by \eqref{eq:loc}, since the projection entries are bounded
by the eigenfunction correlator and have modulus at most one.
Combining the velocity identity with \cite[eq.~(3.51)]{klm}
gives \eqref{eq:conductivity-p}, equivalently
\begin{equation}\label{eq:kubo}
 \Sigma_F(B)=\pi\int_{\R^2}
   \mathbf 1_{\{h\in B,\ E_1\le F<E_2\}}\,h^{-1}\,dM(E_1,E_2),
 \qquad h=E_2-E_1,\quad B\subset(0,\infty).
\end{equation}
In particular there is no need for a density of \(M\) to define the
measure. Finiteness follows also from Cauchy--Schwarz in
\eqref{eq:conductivity-p}, using the bounded velocity and the variance of \(X\)
on each eigenvector. By stationarity the mean variance, weighted
by \(\abs{\psi_a(0)}^2\) and summed over \(a\), is
\(\frac12\E\sum_{a,y}y_1^2\abs{\psi_a(0)\psi_a(y)}^2\), finite
by \eqref{eq:loc}.

\begin{lemma}\label{lem:columns}
For deterministic \(E\in\R\), the operator \(H-E\) has trivial kernel
almost surely and its inverse \(G_E=(H-E)^{-1}\), taken on its spectral
domain, has coordinate columns through power three. There are
\(\gamma,c,C>0\) independent of \(E\) and \(x\) such that
\begin{equation}\label{eq:columns}
 \PP\!\left(\norm{ e^{\gamma\abs{\cdot-x}}G_E^k\delta_x}_2>t\right)
       \le Ct^{-c},\qquad 1\le k\le3,\quad t\ge1 .
\end{equation}
\end{lemma}

\begin{proof}
Scalar spectral averaging gives
\(\E \ip{\delta_x}{P_I\delta_x}\le\norm{\rho}_{\infty}|I|\).
Indeed, condition off \(x\); the diagonal resolvent at a nonreal
spectral parameter is a scalar reciprocal as a function of \(V_x\).
The integrated imaginary part of this reciprocal is at most
\(\pi\norm{\rho}_{\infty}\). Stieltjes inversion gives the assertion.
In particular there is almost surely no eigenvector at any given
deterministic energy. This argument also works on every deterministic
lattice subgraph.

For \(I_j=[E-2^{-j},E+2^{-j}]\), the probability that the trace
of \(P_{I_j}\) in the ball of radius \(Aj\) around \(x\) exceeds
\(1/2\) is \(O_A((1+j)^d2^{-j})\).
On its complement each normalized eigenvector of energy in \(I_j\)
has at least half its squared mass outside the ball. Therefore
\[
 \ip{\delta_x}{P_{I_j}\delta_x}
   \le 2\sum_{\abs{z-x}>Aj}\sum_a
                       \abs{\psi_a(x)\psi_a(z)}^2 .
\]
Use \eqref{eq:loc}, choose \(A\) large and apply Markov's inequality
with threshold \(2^{-20j}\). Except on an event of probability
\(O((1+J)^d2^{-J})\), this threshold holds for every \(j\ge J\).
Dyadic integration of the coordinate spectral measure gives
\(\norm{G_E^k\delta_x}_2\le C2^{kJ}\) for \(k\le6\).
For \(k\le3\), Cauchy--Schwarz in the eigenbasis gives
\[
  \abs{(G_E^k)(z,x)}^2
      \le \left(\sum_a\abs{\psi_a(x)\psi_a(z)}\right)
                        \norm{G_E^{2k}\delta_x}_2 .
\]
Sum with a small exponential weight in \(\abs{z-x}\), then apply
\eqref{eq:loc} and Markov's inequality to this weighted sum. Combined
with the unweighted power bound this proves \eqref{eq:columns}.
\end{proof}

\section{Thin shells for real Green functions}\label{sec:shell}

In this section work at a deterministic energy \(E\). Write \(G=G_E\),
\(g_{xy}=G(x,y)\), \(J=2+\abs E\), and
\[
 D(x,x)=0,\qquad D(x,y)=-\log\abs{g_{xy}}\quad(x\ne y),\qquad
 D_y=D(0,y).
\]
The choice \(D(x,x)=0\) is only a convention for the shell count.
The off-diagonal entries are nonzero almost surely, as shown below.
We will prove the bound
\begin{equation}\label{eq:shellmain}
 S_T(w):=\sum_y\PP(\abs{D_y-T}\le w)
          \le C J^C w(T+w)^{d-1}\qquad(T,w\ge1).
\end{equation}
Here and below \(C J^C\) denotes a fixed polynomial bound in \(J\).
We first use \eqref{eq:columns} only for \(k=1\). Constants below
depend on the site law, the dimension and the constants in that bound.

\subsection{Local estimates}

Scalar spectral averaging excludes the energy \(E\) as an eigenvalue
of every deterministic finite deletion, simultaneously by countability.
If \(U\) includes the deleted coordinates, \(D_0=U^*GU\) is invertible.
A nonzero vector \(b\) in its kernel would give an exterior
eigenvector \(GUb\) by the equation \((H-E)GUb=Ub\).
The deleted inverse, evaluated on finite exterior inputs, is therefore
the exterior restriction of \(G-GUD_0^{-1}U^*G\).
The same identity holds for exterior inputs in \(\operatorname{Dom}(G)\).
This yields the real Schur identities by solving the rows, including
the identities for further deletions.

Real inverse entries on these deterministic subgraphs have polynomial
upper tails, uniformly in the deletion and \(E\). For a single
diagonal this follows from a scalar Schur complement. For a pair,
condition outside the pair and write its compressed real inverse as the
inverse of a fixed symmetric \(2\times2\) matrix plus the diagonal
\((V_1,V_2)\). On \(\abs{V_i}\le t^{1/4}\), put \(s=V_1\) and
\(b=V_2-V_1\). For each \(b\) the exceptional set of \(s\) on which
the inverse norm exceeds \(t\) has length at most \(4/t\), since \(s\)
adds a scalar matrix. Bounded density gives probability \(O(t^{-3/4})\)
on this box. The moment assumption bounds its complement by a
negative power of \(t\).

To see that \(g_{xy}\ne0\) almost surely for \(x\ne y\), take a
shortest nearest-neighbor path and delete the path vertices and
all their neighbors at once. In the finite Schur cofactor for
\(g_{xy}\) the coefficient of the product of the off-path potentials
is the cofactor on the path, namely \(\pm1\).
No path vertex has an exterior neighbor and a shortest path has no
chord. This cofactor is thus a nonzero multiaffine polynomial in
independent continuous variables. If \(x,y\) are adjacent, the
Schur matrix has bounded size and its determinant has a polynomial
upper tail after scaling by a fixed power of \(J\).
A multiaffine polynomial in a fixed number \(n\) of independent
bounded-density variables, with full product coefficient of modulus
one, has probability \(O_n(\epsilon^{1/n})\) of modulus less than
\(\epsilon\le1\). This follows by induction, splitting according to
whether the coefficient of the last variable has modulus below
\(\epsilon^{(n-1)/n}\) and using scalar density on the complement.
For the path cofactor this is applied to the off-path variables
after conditioning on the path variables. We obtain
\begin{equation}\label{eq:adjacent}
 \PP(D(x,y)>C\log J+t)\le Ce^{-ct}\quad(x\sim y,\ t\ge0).
\end{equation}
The scalar Schur formula also gives a polynomial upper tail for
\(\abs{g_{xx}}^{-1}/J\). The same arguments apply in finite boxes
containing the relevant vertices.

For distinct \(x,y,z\), condition off \(z\) and write the scalar
Schur identities \(g_{xy}=b+pq/u\), \(g_{xz}=p/u\),
\(g_{zy}=q/u\), where \(u=V_z-a\); \(pq\ne0\) almost surely
by the off-diagonal nonvanishing on the full graph. The absolute
ratio \(\abs{g_{xy}/(g_{xz}g_{zy})}\) is \(\abs{u(1+bu/(pq))}\).
If this expression has a second root \(v_0\), it equals
\(\abs u\abs{u-v_0}/\abs{v_0}\), which is at least half the smaller
of \(\abs u,\abs{u-v_0}\). If \(b=0\) it equals \(\abs u\).
Bounded density thus yields
\begin{equation}\label{eq:triangle}
 \PP(D(x,y)>D(x,z)+D(z,y)+t\mid V_{z^c})\le Ce^{-ct}.
\end{equation}
When \(z\) is an endpoint the forward inequality holds with no error.
When \(x=y\), any needed bound on the defect \(-2D(x,z)\)
follows from the column tail in \eqref{eq:columns}.

For \(\chi\) the indicator of a finite set containing \(x\) and
excluding \(y\), the entrywise identity
\(G[H,\chi]G=[\chi,G]\) follows from the two column equations and
the finite support of \(\chi\). In particular,
\begin{equation}\label{eq:cut}
 \abs{g_{xy}}\le\sum_{(u,v)}\abs{g_{xu}}\abs{g_{vy}},
\end{equation}
summing over both orientations of the edges crossing the cut.
If a cut and its endpoints belong to a box of radius polynomial
in \(R\ge J\), then outside an event of probability \(O_N(R^{-N})\)
all the forward triangle defects for triples in that box are
\(O_N(\log R)\), every adjacent \(D\) is \(O_N(\log R)\) from above,
and each \(\abs{g_{xx}}\) is at most \(R^{C_N}\).
This is a union bound from \eqref{eq:columns},
\eqref{eq:adjacent} and \eqref{eq:triangle}.
In particular, for the cut \(\abs{u-x}<r\) with
\(2\le r<\abs{x-y}\), there is a point \(u'\) at distance \(r\)
from \(x\) with
\begin{equation}\label{eq:reverse}
 D(x,u')+D(u',y)\le D(x,y)+C_N\log R.
\end{equation}
Take a maximizing term in \eqref{eq:cut}, and move whichever
endpoint is inside the cut to the outside endpoint by
\eqref{eq:triangle}. Factors associated with a diagonal or with
the number of edges cost at most \(O_N(\log R)\).

Chaining \eqref{eq:adjacent} and \eqref{eq:triangle} along a
shortest path and bounding the negative part by
\eqref{eq:columns} gives
\begin{equation}\label{eq:moments}
 \norm{D(x,y)}_{L^p}\le C_p\abs{x-y}\log J,\qquad
 D(x,y)\ge\gamma\abs{x-y}-Z_x,\qquad
 \PP(Z_x>t)\le Ce^{-ct}.
\end{equation}
Here \(Z_x\) is the positive logarithm of the weighted norm in
\eqref{eq:columns}. The upper bound before taking moments is
\(\PP(D(x,y)>C\abs{x-y}(\log J+t))\le C\abs{x-y}e^{-ct}\),
by a union bound for the individual steps. The moment bound in
\eqref{eq:moments} uses the triangle inequality for \(L^p\) on the
sum of the step costs and positive defects.

\subsection{A deterministic norm and its error}

We claim that a norm \(\mu\) on \(\R^d\) satisfies
\begin{equation}\label{eq:homog}
 \begin{gathered}
      c\abs v\le\mu(v)\le C\log J\abs v,\\
 \PP\!\left(\max_{\abs x,\abs y\le R}
  \abs{D(x,y)-\mu(y-x)}>R^{0.95}\right)\le C_N R^{-N}
       \qquad (R\ge C_N J^{C_N}).
 \end{gathered}
\end{equation}
The tolerance in the second line can be multiplied by any fixed
positive constant by increasing the required scale.
Let \(m(x)=\E D(0,x)\). By stationarity and \eqref{eq:triangle},
\(m(x+y)\le m(x)+m(y)+C\) whenever \(0,x,x+y\) are distinct.
By \eqref{eq:moments} we may add a constant \(A_0\) and put
\(f(x)=m(x)+A_0\) for \(x\ne0\), \(f(0)=0\), to obtain a
symmetric subadditive function with
\(c\abs{x}\le f(x)\le C\log J\abs{x}\).
On lattice vectors set \(\mu(x)=\lim_{n\to\infty}f(nx)/n\) by
subadditivity. Its subadditivity, rational homogeneity and the two
bounds extend it to a norm on \(\R^d\), with \(\mu\le f\) on lattice
vectors.

We first estimate fluctuations about \(m\). Take
\(r=\lfloor R^{1/3}\rfloor\), where \(R\ge J\) is large.
With probability \(1-O_M(R^{-M})\), the local estimates from
\eqref{eq:adjacent}--\eqref{eq:moments} hold simultaneously in
\(\abs x\le R^3\) with logarithmic error \(C_M\log R\), and
\begin{equation}\label{eq:linearD}
 \gamma\abs{x-y}-C_M\log R\le D(x,y)
                  \le C_M\abs{x-y}\log R .
\end{equation}
The last upper bound follows by concatenating nearest-neighbor steps.
Fix \(x,y\) in the central box with \(\abs{x-y}\le R\).
Use paths with \(O_M(R\log R/r)+2\) steps of length \(r\), allowing
a shorter last step. Path vertices lie in the larger box. For a step
\((a,b)\) use the logarithmic cost from its Dirichlet Green entry
in the box of radius \(\ell=\lceil C'_M r\log R\rceil\) about \(a\),
clipped to \([0,C''_M r\log R]\). A zero entry or a singular
finite matrix is assigned the upper clip. On an event of probability
\(1-O_M(R^{-M})\), every such cost differs from \(D(a,b)\) by
at most \(C_M\log R\). To check this, restrict the full inverse
column at \(a\) to the box. The boundary error decays exponentially
in \(\ell\), times the full weighted column norm. The finite inverse
norm, by spectral averaging and a trace bound, and the full weighted
norm are polynomial in \(R\) simultaneously outside arbitrarily
small inverse-power probabilities. By choosing \(C'_M\) large,
the entrywise error is smaller than half the full entry in absolute
value by \eqref{eq:linearD}. Clipping at zero costs \(O_M(\log R)\);
the upper clip may be taken inactive on this event.

Partition the lattice into blocks of side \(\ell\) and require
the paths to have at most \(C'''_M(\log R)^2\) departures in each
block. These are deterministic constraints. On the good event
there exists a path satisfying them obtained by iterating
\eqref{eq:reverse} toward \(y\) until the final short step.
Each step reduces the remaining \(D\)-value by at least
\(\gamma r/2\) for large \(R\), using \eqref{eq:linearD}. This
bounds both the number of steps and their spatial extent.
For any two departure sites \(a,b\) in one block the remaining
values \(D(a,y),D(b,y)\) differ by at most \(C_M\ell\log R\),
using the forward triangle bounds in both directions. Hence
the block departure count is at most \(C'''_M(\log R)^2\).
The deterministic class is nonempty since the construction works
on an event of positive probability. The zero-step case is allowed
for coincident endpoints.
Let \(F_*\) be the minimum cost. The forward triangle bound gives
\[
 F_*\ge D(x,y)-C_M R(\log R)^2/r
\]
on the good event. The constructed path gives the reverse inequality
with the same error by \eqref{eq:reverse}. The mean comparison follows
with error \(O_M(R(\log R)^2/r+1)\) by Cauchy--Schwarz on the
exceptional event, using \eqref{eq:moments} and the deterministic
polynomial bound on \(F_*\).

To concentrate \(F_*\), independently redraw one block of potentials.
For an original minimizing path, the increase after a redraw is at most
the sum of maximal costs of its steps whose boxes touch that block.
Denote these bounds by \(b_i\) for a fixed ordering of minimizing
paths. Deterministically
\[
 b:=\max_i b_i\le C_M r(\log R)^3,\qquad
 \sum_i b_i^2\le C_M Rr(\log R)^5=:v_*,
\]
since each step touches a bounded number of blocks, and only departures
in a bounded number of neighboring blocks can contribute to \(b_i\).
Increase \(v_*\) if necessary so \(v_*\ge b^2\).
If \(Z=F_*-\E F_*\), variance tensorization under independent
redraws gives, for integers \(q\ge1\),
\[
 \operatorname{Var}(\abs Z^q)
   \le C q^2 v_*\,\E(\abs Z+b)^{2q-2}.
\]
By exchangeability it suffices to consider changes that increase
\(F_*\); apply the mean-value bound to each such change with its
bound \(b_i\). For \(q=1\) this gives the starting second moment
(one may apply tensorization to \(F_*\) itself).
For \(q\ge2\), bound \((\E\abs Z^q)^2\) by
\((\E\abs Z^{2q-2})^{q/(q-1)}\) and induct to get
\(\E\abs Z^{2q}\le C_q v_*^q\).
Thus \(D(x,y)\) is within \(R^{0.8}\) of \(m(y-x)\) outside
an event of probability \(O_N(R^{-N})\), using \(r=\lfloor R^{1/3}\rfloor\)
and sufficiently many moments. In this argument \(M\) in the Green
function estimates is chosen large relative to the required \(N\).
Fixed multiples of the box size and polynomially many pairs are
handled by increasing the constants and the probability exponent.

It remains to estimate \(f-\mu\). For an integer \(s\ge J\) let
\(\mu_s\) be the gauge of the convex hull of \(u/f(u)\) over
lattice points with \(\abs u=s\).
The coordinate steps show \(\mu_s\le C\log J\abs{\cdot}\) and
\(\mu\le\mu_s\). Express a given lattice vector as a positive real
combination of at most \(d+1\) such steps at total \(f\)-cost
\(\mu_s\) of the vector. Round the coefficients down and use
subadditivity and the bound on \(f\) for the lattice remainder.
This gives
\begin{equation}\label{eq:fmus}
 f(x)\le \mu_s(x)+Cs\log J.
\end{equation}
For \(\abs x=s^2\), take a sample where \(D(0,x)\le f(x)+s^{1.6}\),
where all costs of steps of length \(s\) in \(\abs y\le s^6\)
are within \(O(s^{0.8})\) of their means, and where the logarithmic
cut and triangle bounds hold in this box. Such a sample exists by
the concentration estimate at scales \(s\) and \(s^2\), using
stationarity and an inverse-power error with exponent large enough
for the union over the smaller steps. Iterate \eqref{eq:reverse}
with these steps. There are \(O(f(x)/s)\) steps and the path stays
in the prescribed box. The sum of their \(D\)-costs is bounded
by \(D(0,x)+O(f(x)\log s/s+\log s)\). Since
\(\mu_s(u)\le f(u)\) for these steps, their errors cost
\(O(f(x)s^{-0.2})\); the last short step costs at most \(Cs\log J\).
Using \(f(x)\ge c s^2\) and \(s\ge J\) proves
\(\mu_s(x)\le (1+Cs^{-0.2}) f(x)\).
Apply this to the generating lattice points of
\(\mu_{s^2}\) to get \(\mu_s\le(1+Cs^{-0.2})\mu_{s^2}\).

Along \(s,s^2,s^4,\ldots\) the norms tend pointwise to \(\mu\).
Indeed, for any fixed lattice direction \(x\ne0\), choose lattice
points \(u_n\) with \(\abs{u_n}=n\) within bounded distance of
\(nx/\abs x\). Their normalized \(f\)-costs tend to
\(\mu(x)/\abs x\) by comparison via subadditivity with integer
multiples of \(x\). Use \(\mu_n(u_n)\le f(u_n)\), the uniform
Lipschitz bound on \(\mu_n\), and \(\mu\le\mu_n\).
Continuity extends convergence from rational directions.
Taking the product of the comparison factors gives
\(\mu_s\le(1+C's^{-0.2})\mu\). Now \eqref{eq:fmus} with
\(s=\lfloor R^{1/2}\rfloor\) gives a bias of
\(O(R^{0.9}\log J)\) on \(\abs x\le2R\).
For \(R\ge C_N J^{C_N}\) this bias and the fluctuations are
less than any fixed multiple of \(R^{0.95}\).
This proves \eqref{eq:homog}.

\subsection{Charging unsuccessful local estimates}

For fixed \(T\ge1\) put
\[
 H_T^*=\sup_{w\ge w_0}\frac{S_T(w)}{w(T+w)^{d-1}},
\]
where \(w_0\ge1\) will be fixed below. It is finite for each \(T\):
\eqref{eq:moments} bounds \(S_T(w)\) by \(C(T+w)^d\).
Suppose \(B_y\) has conditional probability at most \(q\) given
all potentials outside a predetermined set of at most \(m\ge1\)
sites, which may depend on \(y\). A local event on those sites
of unconditional probability at most \(q\) is an example. Then
for \(w\ge w_0\),
\begin{equation}\label{eq:charge}
 \sum_y\PP(B_y,\abs{D_y-T}\le w)
    \le C H_T^* \sqrt q\,(w+m^2)(T+w+m^2)^{d-1}.
\end{equation}
For the proof, a single-site redraw changes \(D_y\) by a variable
with a uniformly exponential tail when the other sites are fixed,
outside a null set. The entry \(g_{0y}\) is a ratio of affine
functions of the one variable by the rank-one resolvent identity.
Constant factors cancel in the logarithmic difference. For a
real root \(a\) the logarithm of \(\abs{V-a}/(1+\abs a)\) has
uniform exponential tails in both directions. For the lower
tail at threshold \(\epsilon\), use bounded density if
\(\abs a\le\epsilon^{-1/2}\), and the absolute moment bound
otherwise. The upper tail follows from
\(\abs{V-a}/(1+\abs a)\le 1+\abs V\). Successive redraws of
at most \(m\) variables therefore give \(C m e^{-ct/m}\) for
the tail at \(t\) of two independent conditional copies of \(D_y\).
Comparing to an opposite side of a conditional median \(M_y\)
gives a deviation bound \(C e^{-c't/m^2}\), increasing \(C\)
at \(t\le C' m^2\).

Let \(b=C''m^2\) so the probability conditional on the outside
of \(\abs{D_y-M_y}\le b\) is at least \(1/2\).
On the event \(j=\lfloor(\abs{M_y-T}-w)_+/b\rfloor\) for the
outside configuration, the conditional probability of the joint
event is at most \(\min(q,C e^{-cj})\le C\sqrt q e^{-cj/2}\).
On the same configurations the conditional probability of
\(\abs{D_y-T}\le w+(j+2)b\) is at least \(1/2\).
Compare with twice that probability and sum over \(j\) and
\(y\). The definition of \(H_T^*\) gives \eqref{eq:charge}.

For \(R\) sufficiently large relative to \(J\), use the following
tests at \(y\), in the box of radius \(K_0R\) about \(y\)
for a sufficiently large fixed \(K_0\), with \(\delta=R^{0.95}\).
\begin{enumerate}
 \item For every pair \(a,b\) in the box the error in
       \(D(a,b)=\mu(a-b)+O(\delta)\) is at most \(\delta\).
 \item In that box \(\log^+\abs{g_{aa}}\le\delta\).
 \item For every pair there \(D_a\le D_b+D(b,a)+\delta\).
\end{enumerate}
Denote failure by \(B_y(R)\). For any fixed \(K_1\ge1\)
and any prescribed \(N\),
\begin{equation}\label{eq:badtests}
 \sum_y\PP(B_y(R),\abs{D_y-T}\le K_1R)
             \le C_N H_T^* R^{-N} T^{d-1}.
\end{equation}
We use this when \(R\ge w_0\) and \(R\ge C_N J^{C_N}\).
For the third test, \eqref{eq:triangle} and \eqref{eq:charge}
with \(m=1\) apply for triples \(0,b,a\) that are distinct.
The other cases are immediate or, when \(a=0\), follow from
the first test with tolerance \(\delta/3\) at \(b,0\).

For the first two tests, use finite boxes centered at \(y\) of
radii \(n_j=2^j\lceil R^2\rceil\), \(j\ge0\).
The column restriction argument used for the clipped costs gives
absolute entry errors \(O(e^{-c n_j})\) outside events of probability
\(O(e^{-c'n_j})\), by imposing exponential thresholds for the
inverse norm and the full column norm. For a pair in the test box,
\eqref{eq:moments} and its upper tail estimate show that a full
off-diagonal entry below \(e^{-c n_j/2}\) has probability at most
\(C R e^{-c'n_j/R}\), after reducing \(c'\) and taking \(R\) above
a fixed power of \(J\). Thus the logarithmic errors, for all such
pairs, are \(O(e^{-c''n_j})\) with failure probability
\(O_M(n_j^{-M})\) for any \(M\). The diagonal test uses the Lipschitz
function \(x\mapsto\log^+x\) on nonnegative \(x\).
Mark any first-box failure at tolerance \(\delta/6\), and each
later comparison of consecutive boxes whose error exceeds \(2^{-j}\).
Each mark has probability \(O_M(n_j^{-M})\) by \eqref{eq:homog}
at the initial scale and the finite-box estimates thereafter.
Outside the marks, telescoping and almost sure convergence imply
the desired tests at tolerance \(\delta/3\), for \(R\) large.
Every mark is local to \(O(n_j^d)\) sites. Apply \eqref{eq:charge}
with those sites and sum over \(j\), choosing \(M\) large relative
to \(N,d\); this proves \eqref{eq:badtests}. All probability
bounds just used can also be summed over polynomially many pairs,
as their inverse-power exponents were arbitrary.

\subsection{Parallel volumes and the bounded-width shell}

For a nonempty finite set \(S\subset\R^d\) write
\(V_S(r)=\vol\{z:\dist_\mu(z,S)\le r\}\).
Assign each point to a nearest seed, breaking ties by a fixed order.
Each resulting region is star-shaped about its seed. This follows
from the triangle inequality along a segment toward the seed, also
preserving every strict comparison with a higher-priority seed.
In polar coordinates about each seed in the assigned region, the
radial density divided by \(r^{d-1}\) is nonincreasing, because
each ray contributes an initial interval. Integrating the rays
and summing over seeds gives, for \(0<l<L<B\),
\begin{equation}\label{eq:volume}
 V_S(B)-V_S(B-l)\le
     \frac lL\left(\frac B{B-L}\right)^{d-1}
                   \bigl(V_S(B)-V_S(B-L)\bigr).
\end{equation}
Here \(r\) is \(\mu\)-distance along each ray, a constant multiple
of Euclidean radius on that ray. The inequality compares two
intervals with the same right endpoint.

Fix \(T\) large and put \(R=w^{1.02}\), \(\delta=R^{0.95}\),
\(e=10\delta\), where \(w_0\le w<T^{0.96}\).
Let \(\abs{t-T}\le2w\) and define the random seed set
\[
                    S=\{z\in\Z^d:D_z\le t-R\}.
\]
After enlarging the threshold on \(T\), \(0\in S\); finiteness
almost surely follows from \eqref{eq:moments}. Write
\(\mathcal E=C_N H_T^* R^{-N}T^{d-1}\). We show
\begin{align}
 S_t(w)&\le
      \E\bigl[V_S(R+w+e)-V_S(R-w-e)\bigr]+\mathcal E, \label{eq:volume1}\\
 \E\bigl[V_S(R+w+e)-V_S(R-3w+3e)\bigr]
          &\le S_{t-w+2e}(2w)+\mathcal E.                        \label{eq:volume2}
\end{align}
Tile \(\R^d\) by unit cubes centered at lattice sites. Passing from
the center to a point of a cube costs at most \(C\log J\le\delta\)
in \(\mu\)-distance.

Here are the two implications on a successful local test at \(y\).
First, a seed within \(\mu\)-distance \(r_0\le2R\) gives
\(D_y\le t-R+r_0+2\delta\) by the forward and local norm tests.
Second, if \(D_y\le t-R+a\) with \(a=R+O(w)\), there is a seed
within distance \(a+6\delta\). The origin supplies one if it is
that close. Otherwise apply \eqref{eq:cut} with endpoints \(y,0\)
on the boundary of the \(\mu\)-ball about \(y\) of radius
\(a+5\delta\). The local norm test bounds the first cost of each
crossing term from below by \(a+3\delta\). The number of terms is
polynomial in \(R\), hence some second endpoint has \(D\)-value
at most \(t-R\) and lies within distance \(a+6\delta\).
If the origin is a crossing endpoint it is already a seed within
that distance. Both implications use only the box at \(y\), since
\(\mu\ge c\abs{\cdot}\).

If \(D_y\in[t-w,t+w]\) and the tests succeed, the first implication
excludes a seed close enough for the cube to meet the inner parallel
body in \eqref{eq:volume1}. The second puts the entire cube in the
outer body. Failures at such \(y\) are paid for by \eqref{eq:badtests}.
This proves \eqref{eq:volume1}.
For \eqref{eq:volume2}, consider a cube meeting the displayed
volume difference. If its tests succeed, the first implication
gives \(D_y\le t+w+2e\). If \(D_y<t-3w+2e\), the second
implication puts the entire cube in the inner body: its resulting
distance bound \(R-3w+2e+7\delta\) is smaller than
\(R-3w+3e\). This gives \(t-3w+2e\le D_y\le t+w+2e\).
For a cube with failed tests, its center cannot be a seed and
it has a seed within \(2R\). At the first successful larger scale
\(2^{j+1}R\), the forward test with this seed gives
\(\abs{D_y-T}\le C 2^jR\), while the tests at \(2^jR\) failed.
Such a successful scale exists almost surely by the probability
bounds for the tests and summability. Summing \eqref{eq:badtests}
over these scales proves the stated error.

Apply \eqref{eq:volume} with \(B=R+w+e\),
\(l=2w+2e\) and \(L=4w-2e\), then use
\eqref{eq:volume1}--\eqref{eq:volume2}. Dividing by the smaller width gives
\begin{equation}\label{eq:iter}
 \frac{S_t(w)}w\le
 (1+Cw^{-0.02})\frac{S_{t-w+2e}(2w)}{2w}
                   +C_N H_T^*T^{d-1}w^{-N},
\end{equation}
with an arbitrary fixed \(N\) after choosing the earlier exponent
large. We used \(w/R=w^{-0.02}\) and \(e/w=10w^{-0.031}\).
For \(w\ge T^{0.96}\) at center \(T\), the desired relative
bound holds with a uniform constant. It also holds for
\(\abs{t-T}\le2w\) and \(T^{0.96}\le w\le2T^{0.96}\).
For these assertions first discard \(\abs y>C(T+w)\) by
\eqref{eq:moments}, at exponentially small total cost.
On the remaining box, \eqref{eq:homog} places the counted sites
in a \(\mu\)-annulus of radii \(t\pm(w+C(T+w)^{0.95})\)
except for an arbitrarily small inverse-power error. Count lattice
sites by unit cubes, padding radii by \(C\log J\); the volume
is \(O(w(T+w)^{d-1})\). For \(w\) comparable to or larger than
\(T\), the crude ball count suffices. When \(T\) is less than a
fixed power of \(J\), the crude count gives the polynomial factor
allowed in \eqref{eq:shellmain}.

Starting at \(t=T\), iterate \eqref{eq:iter} to width
\(T^{0.96}\), with the last width allowed to exceed this by a
factor of two. The changed centers satisfy
\(\abs{t'-T}\le2w'\) because \(t'=t-w+2e,\ w'=2w\), and
\(2e\le w\) for large \(w_0\).
The product of factors is bounded by
\(\exp(C'w_0^{-0.02})\), and the sum of errors after normalization
by \(T^{d-1}\) is at most \(C'_N w_0^{-N}H_T^*\).
With \(w_0\) a sufficiently large fixed power of \(J\), take the
supremum and absorb this error to obtain a uniform bound on \(H_T^*\)
in the large-\(T\) range. For \(1\le w<w_0\) use monotonicity in
the width. This completes \eqref{eq:shellmain}.

\subsection{Weights and a lower shell count}

Let \(E'\) be a second deterministic energy with \(\abs{E'-E}\le1\);
we still count the shell at \(E\). Let \(\gamma'>0\) be sufficiently
small and put
\[
 Q_i=2+\abs{V_i}+
 \sum_{a\in\{E,E'\}}\left(
   \abs{G_a(i,i)}^{-1}
     +\sum_{j=1}^3\norm{e^{\gamma'\abs{\cdot-i}}G_a^j\delta_i}_2
 \right).
\]
If \(E'=E\) use a single copy. For \(p=y-e_1\) distinct from
\(0,y\), put \(U_y=(D_y-D_p)_+\); for the other sites put \(U_y=0\).
We claim that for \(T,w\ge1\) and \(k\ge0\),
\begin{equation}\label{eq:weight}
 \sum_y\PP\bigl(\abs{D_y-T}\le w,\ \log Q_0+\log Q_y+U_y\ge k\bigr)
       \le C J^C e^{-ck} w(T+w)^{d-1}.
\end{equation}
Use \eqref{eq:triangle}, \eqref{eq:charge} and
\eqref{eq:shellmain} for the case when the forward defect in
\(D_y-D_p\le D(p,y)+\text{defect}\) is at least \(k/4\).
It remains to bound the contribution of
\(D(p,y)\), \(\log Q_0\), or \(\log Q_y\) exceeding \(k/4\).
Each has an exponential tail with polynomial prefactor in \(J\)
from the local and column estimates. We need a bound on their
intersection with the shell.

Approximate the Green entries and columns by those in boxes of
radius \(n\) about the site of interest. At the bounded separation
in \(D(p,y)\), the argument for the finite-box tests gives
logarithmic error \(O(e^{-cn})\) outside events of probability
\(C J^C e^{-c'n}\). For the columns, restrict
\((H-a)G_a^j\delta_i=G_a^{j-1}\delta_i\) to the box for
\(j=1,2,3\) (with \(G_a^0=I\)).
On the event where the full weighted norms and the finite inverse
norm are at most \(e^{\gamma n/20}\), the omitted boundary terms
decay exponentially in \(n\). Iterating the finite inverse at
most three times and using \(\gamma'\le\gamma/4\) shows
exponentially small error in the smaller weighted norm, including
the part outside the box. The complement of the event has the
claimed probability by \eqref{eq:columns} and spectral averaging.
The same accuracy for the logarithm of the diagonal reciprocal
follows after excluding exponentially small diagonals by the
scalar reciprocal tail. Telescoping along doubled box radii
therefore applies also to \(\log Q_i\).

Start at \(n=\lceil k\rceil+n_0\), for a fixed large \(n_0\).
Mark the first finite estimate if it exceeds \(k/8\), and
the later comparisons if a change between consecutive doubled
radii exceeds \(2^{-j}\) at level \(j\ge1\).
For large \(k\), exceeding \(k/4\) requires a mark.
Their probabilities are at most \(C J^C e^{-c 2^j n}\);
they depend on \(O((2^j n)^d)\) sites. Apply
\eqref{eq:charge}, now using \eqref{eq:shellmain} in the
comparison, and sum the marks. The polynomial size of the
conditioning sets is absorbed in the exponential decay.
The weighted estimate for \(1\le w<w_0\) follows by enlarging
to \(w_0\) and paying a power of \(J\).
Bounded \(k\) follows directly from \eqref{eq:shellmain}.
This proves \eqref{eq:weight}.

For energies in a fixed compact set, there are constants
\(\varepsilon,C,K,M_1,c>0\) such that for each fixed \(s\in(0,1)\)
and all sufficiently large \(L\) one has
\begin{equation}\label{eq:crossing}
 \sum_{\substack{\varepsilon L\le y_1\le CL\\
                  0\le y_j\le\varepsilon L,\ j\ge2}}
  \PP\bigl(Q_0,Q_y\le M_1,\ 
            s e^{-K}e^{-L}\le\abs{g_{0y}}\le s e^{-L}\bigr)
                        \ge c L^{d-1}.
\end{equation}
The constants can be selected before \(s\).
To prove this put \(T=L+\log(1/s)\) and consider lattice lines
parallel to \(e_1\) in the displayed box. By
\eqref{eq:moments}, each line has probability at least \(3/4\)
of starting with \(D<T\) and ending with \(D\ge T\)
when \(\varepsilon\) is small and \(C\) large. Apply Markov's
inequality to \(\abs{D}\) at the initial point and the exponential
lower tail to the final point. There are of order \(L^{d-1}\)
lines, with one line in dimension one. Count the first crossing
from below on each. A crossing with overshoot \(D_y-T>K\)
has \(U_y>K\). Summing \eqref{eq:weight} on unit bands of
overshoot, with \(w\) and \(k\) of the order of the overshoot,
makes the expected number of excessively large overshoots at
most \(C e^{-cK} L^{d-1}\), since \(T\le2L\) for large \(L\).
For crossings of overshoot at most \(K\), the expected cost of
discarding those with exceptional \(Q_0\) or \(Q_y\) is at most
\(C_K M_1^{-c} L^{d-1}\). Choose \(K\) and then \(M_1\) so
these costs are smaller than half the expected initial count.
The remaining crossings give \eqref{eq:crossing}.

\section{The two-energy lower bound}\label{app:resonance}

Take \(E_1,E_2\) in a fixed compact interval, \(h=E_2-E_1>0\)
small, and \(L=\log(1/h)\). Use \eqref{eq:crossing} at \(E_1\),
using \(E'=E_2\) in \(Q_i\). Let \(A_y\) be the event in that
bound and set \(G_j=G_{E_j}\). The count supplies
\(\sum_y\PP(A_y)\ge cL^{d-1}\) over the displayed deterministic box.
On \(A_y\),
\[
        B_i=\ip{G_1\delta_i}{G_2\delta_i}\qquad(i=0,y)
\]
is bounded above and bounded away from zero. Indeed
\[
 \norm{(G_2-G_1)\delta_i}
       \le \tfrac h2(\norm{G_1^2\delta_i}+\norm{G_2^2\delta_i})
\]
by the spectral theorem and the scalar inequality for the product
of two inverse energy distances. Also
\(\norm{G_1\delta_i}\ge\abs{G_1(i,i)}\ge M_1^{-1}\).
Put \(t_j=G_j(0,y)/(h\sqrt{B_0B_y})\). The spectral identity
\((G_2-G_1)(i,l)=h\ip{G_1\delta_i}{G_2\delta_l}\)
and the exponential column bounds imply \(t_2-t_1=o(1)\) uniformly
on \(A_y\), because \(\abs y\ge\varepsilon L\).
Choose \(s>0\) in \eqref{eq:crossing} small after \(M_1,K\)
are fixed, so that for small \(h\) we have
\(0<c_*\le\abs{t_j}\le0.003\), uniformly.

Change the pair potentials by increments with reciprocals
\[
     d_0=-G_1(0,0)+hB_0 x,\qquad d_y=-G_1(y,y)+hB_y z ,
\]
where \(x,z\) are the roots with sum \(-1+t_2^2-t_1^2\) and
product \(t_1^2\), and \(x\) is the root near \(-1\).
The roots exist and satisfy \(-1.01<x<-0.99\), \(\abs z<0.001\)
by the bounds on \(t_j\). The reciprocals and the increments
stay bounded in modulus and bounded away from zero.
Define \(H^*=H+U\operatorname{diag}(1/d_0,1/d_y)U^*\).
Conjugating \(\operatorname{diag}(d_0,d_y)+U^*G_jU\) on both
sides by \(\operatorname{diag}(B_0^{-1/2},B_y^{-1/2})\) and
dividing by \(h\), we obtain respectively
\[
   \begin{pmatrix}x&t_1\\t_1&z\end{pmatrix},
              \qquad
   \begin{pmatrix}x+1&t_2\\t_2&z+1\end{pmatrix}.
\]
The sum and product conditions make both determinants zero.
Their null vectors can be taken as \((\alpha,1)^\top\) and
\((1,\beta)^\top\), where
\(\alpha=-t_1/x\), \(\beta=-t_2/(1+z)\).
Both \(\abs{\alpha}\) and \(\abs{\beta}\) are bounded
away from zero and at most \(0.01\).
After multiplication of the null vectors by
\(\operatorname{diag}(B_0^{-1/2},B_y^{-1/2})\), call them \(w_j\).
The vectors \(G_jUw_j\), normalized to length one, are
eigenvectors \(\psi'_j\) of \(H^*\) at exactly \(E_j\).
This follows from the column equations and the null-vector
identities. Conversely any eigenvector at that energy is a column
combination of this form, since the original \(H\) has no
eigenvector there. Thus the two eigenvalues are simple even
when they are embedded.

The normalization factors are bounded above and away from zero.
Each scaled column has norm \(1+O(h)\), since
\(\norm{G_j\delta_i}^2=B_i+O(h)\), and their cross inner
products decay exponentially in \(r=\abs y\). The dominant columns
and the diagonal reciprocal bounds give
\(\abs{\psi'_2(0)},\abs{\psi'_1(y)}\ge c\).
Before normalization the contribution from two columns at \(y\)
to the dipole is \(\beta(y_1+O(1))\). Indeed its inner product
with \(X-y_1\) is uniformly bounded in modulus by the weighted
column bounds and the unweighted inner product equals \(B_y\).
The origin-origin term is bounded. The mixed terms cost
\(O((1+L)e^{-cr})\) by the exponential weights, with a possibly
smaller \(c\). Hence the absolute dipole is at least \(cL\)
for large \(L\). As changing diagonal potentials leaves \(v\)
unchanged, the simple eigenprojections \(Q'_j\) of \(H^*\)
at \(E_j\) satisfy
\begin{equation}\label{eq:exactres}
                     \abs{(Q'_2 v Q'_1)(0,y)}\ge c h L .
\end{equation}

We explain the limiting step used to give this exact resonance
positive measure. Suppose \(A\) is self-adjoint with a simple
eigenvalue \(E\) and unit eigenvector \(\psi\), and that \(D\)
is self-adjoint with \(\norm D\le 1/2\). For
\(P_\eta=\mathbf 1_{[E-\eta,E+\eta]}(A+\eta D)\)
one has strong convergence to the orthogonal projection onto
\(\C\psi\). For \(\xi\in\operatorname{Dom}(A)\),
\(\norm{P_\eta(A-E)\xi}\le(3\eta/2)\norm\xi\), and the range of
\(A-E\) is dense in \(\psi^\perp\). If \(a=\ip{\psi}{D\psi}\),
choose \(\xi\) in this domain so that
\(\norm{(A-E)\xi+(D-a)\psi}\le r_0\).
Then \(\psi+\eta\xi\) has residual at \(E+\eta a\) of norm at most
\(\eta r_0+\eta^2\norm{(D-a)\xi}\). By spectral calculus the
distance from \(E+\eta a\) to the complement of the interval is
at least \(\eta/2\). This gives
\(\limsup_{\eta\downarrow0}\norm{(1-P_\eta)\psi}\le2r_0\).
Take \(r_0\) to zero. This argument needs no spectral isolation.

For each fixed \(y\) redraw the two potentials independently;
the resulting operator has the original law. On the original
event \(A_y\), restrict the redrawn values to
\(V_i+1/d_i+\eta r_i\), with \(\abs{r_i}\le1/2\).
All these values lie in a common compact interval, so the
redrawing law has density at least \(c\eta^2\) in the two
\(r_i\) coordinates. The operator on this square equals
\(H^*+\eta D\) with \(\norm D\le1/2\).
Let \(I_j(\eta)=[E_j-\eta,E_j+\eta]\). Strong convergence at
each of the two energies, \eqref{eq:exactres}, and Fatou's
lemma give
\begin{equation}\label{eq:redraw}
 \liminf_{\eta\downarrow0}\eta^{-2}
      \E\abs{(P_{I_2(\eta)} v P_{I_1(\eta)})(0,y)}^2
                    \ge c h^2 L^2\PP(A_y).
\end{equation}
The limit is at fixed \(h\). The exterior is unchanged by the
redraw, and the argument uses the original law after averaging
over the original sample, including the original pair potentials.
Sum \eqref{eq:redraw} over the finite deterministic box in
\eqref{eq:crossing}. By \eqref{eq:measure} we obtain
a lower bound \(ch^2 L^{d+1}\) for the lower derivative of \(M\)
on squares centered at \((E_1,E_2)\).
The Lebesgue differentiation theorem gives, on the indicated compact
energy region with \(h=E_2-E_1>0\) sufficiently small,
\[
                  dM(E_1,E_2)\ \ge\
               c h^2(\log(1/h))^{d+1}\,dE_1\,dE_2 .
\]
Use \eqref{eq:kubo}, integrating \(E_1\) over \(F-h<E_1\le F\),
to obtain the measure lower bound of Theorem~\ref{thm:point}.
Integrating over \([2h/5,3h/5]\) also yields the corresponding zero-temperature band lower bound.

\section{Full-spectrum localization at strong disorder}\label{sec:strong}

For completeness we give the localization input for the strong-disorder
application. Let \(V_x=\lambda W_x\) with the \(W_x\) independent and
identically distributed with bounded density and
\(\E\abs{W_0}^p<\infty\) for some \(p>0\).
Fix \(0<s<1\). By scaling and integrating on a unit neighborhood
of the pole and its complement,
\[
     \sup_{a\in\R}\E\abs{\lambda W_0-a}^{-s}
                    \le C_s\lambda^{-s}=:b_s.
\]
Take \(\lambda\) so large that \(2d\,b_s<1\). In any finite
subgraph the real inverse at deterministic energy satisfies
\[
                 \E\abs{G(x,y;E)}^s\le C e^{-c\abs{x-y}}
\]
uniformly in \(E\) and the subgraph. To prove this,
condition off \(x\), apply the bound \(b_s\) to the diagonal
reciprocal and for \(x\ne y\) use
\[
    G(x,y;E)=-G(x,x;E)\sum_{u\sim x} G^{(x)}(u,y;E),
\]
where the superscript denotes deletion of \(x\).
Subadditivity of the \(s\)th power of the modulus permits iteration
on the smaller subgraphs. There are at most \((2d)^n\)
self-avoiding paths of length \(n\) and at least \(\abs{x-y}\)
steps are needed. The resulting geometric series is convergent.
All real finite inverses at a deterministic energy exist
almost surely by scalar spectral averaging. This is the usual
large-disorder fractional-moment argument \cite{am}.

In a finite subgraph, scalar spectral averaging at \(x\) implies
that each eigenvalue visible at \(x\) almost surely lies outside
the spectrum of the deletion at \(x\), since that spectrum is
fixed when conditioning outside \(x\). Hence the eigenvalues
are simple: a second eigenvector in a visible eigenspace could
be chosen to vanish at \(x\), and would give an eigenvector of
the deletion. For an eigenvector \(\psi_a\) visible at \(x\),
its exterior equations express the ratio \(\psi_a(y)/\psi_a(x)\)
as \(-\sum_{u\sim x} G^{(x)}(u,y;e_a)\) for \(x\ne y\).
The scalar spectral-averaging inequality, applied to this
function of energy after conditioning off \(x\), therefore gives
\[
 \E\sum_{\abs{e_a}\le R}
   \abs{\psi_a(x)}^{2-s}\abs{\psi_a(y)}^s
            \le C R\,e^{-c\abs{x-y}} .
\]
The same bound with the sites exchanged and the arithmetic--geometric
mean inequality give the estimate with \(\abs{\psi_a(x)\psi_a(y)}\)
in the sum. For \(\abs{e_a}>R\), that sum is bounded by half the
sum of diagonal spectral masses at the two sites. Their expectation
is \(O(R^{-p_0})\), for \(0<p_0\le\min(p,2)\), by the spectral
theorem and
\(\ip{\delta_x}{|H|^{p_0}\delta_x}\le\norm{H\delta_x}^{p_0}\).
Taking \(R=e^{\alpha\abs{x-y}}\) for a small fixed \(\alpha>0\)
gives the full-line exponential bound in finite volume.

Exhaust the lattice by boxes. Decouple the exterior of each box,
leaving its original diagonal, on the common domain of the diagonal
operator. The bounded hopping parts converge strongly to \(A\),
so the resolvent identity yields strong resolvent convergence at
nonreal \(z\). Coordinate spectral measures converge against
continuous functions vanishing at infinity. The total variation of
a measure is lower semicontinuous under this convergence. Fatou's
lemma gives the full-lattice expected exponential bound on
the total variations of the mixed coordinate spectral measures
\(\mu_{xy}\).

For each fixed \(x\) this implies
\(\sum_y\norm{\mu_{xy}}_{\mathrm{TV}}<\infty\) almost surely.
Time-average the unitarity identity
\(\sum_y\abs{\ip{\delta_y}{e^{-itH}\delta_x}}^2=1\).
The summation and long-time limit can be interchanged by the
total-variation bound. For each \(y\) the limiting time average is
\(\sum_E\abs{\mu_{xy}(\{E\})}^2\), by integrating the phase against
the product of spectral measures and using dominated convergence.
Summing in \(y\) gives the total point mass of \(\mu_{xx}\),
by orthogonal projection at each atom. This point mass is one.
Intersecting the resulting full-probability events over \(x\)
proves pure point spectrum. The point spectrum of each deletion
is countable and fixed after conditioning off the deleted site,
so scalar spectral averaging again excludes it for all visible
eigenvalues. Simplicity now follows as in finite volume, and the
bound on \(\norm{\mu_{xy}}_{\mathrm{TV}}\) is exactly
\eqref{eq:loc}. This completes the proof of
the localization assertion used in Theorem~\ref{thm:point}.

\end{document}